\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1.09in,top=1.04in,bottom=1.01in,headheight=15pt,headsep=20pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{needspace,booktabs,enumitem,xcolor,fancyhdr,tikz}
\usepackage[colorlinks=true,linkcolor=tealref,citecolor=tealref,urlcolor=tealref,
 pdfauthor={Da Wu},pdftitle={Entropy and the Recovery of Corners in Liouville Quantum Triangles}]{hyperref}
\definecolor{tealref}{HTML}{006460}
\definecolor{umber}{HTML}{A34119}
\definecolor{slate}{HTML}{435468}
\definecolor{ink}{HTML}{152536}
\definecolor{mist}{HTML}{F0F3F7}
\definecolor{mint}{HTML}{E1F2EC}
\definecolor{sand}{HTML}{FCECE1}
\setlist{leftmargin=1.55em,itemsep=2pt,parsep=1pt,topsep=4pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Pe}{\mathbb P_{\varepsilon}}
\newcommand{\Ee}{\mathbb E_{\varepsilon}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dmu}{\mathrm d}
\newcommand{\one}{\mathbf 1}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\Wm}{W_{\mathrm{prob}}}
\newcommand{\We}{W_{\mathrm{pair}}}
\newcommand{\pmin}{p_{\min}}
\newcommand{\pmax}{p_{\max}}
\newcommand{\X}{\mathcal X}
\newcommand{\I}{\mathcal I}
\newcommand{\U}{\mathsf U}
\newcommand{\cc}{\mathfrak c_\gamma}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\hnu}{\widehat\nu}
\newcommand{\hm}{\widehat m}
\newcommand{\hf}{\widehat f}
\newcommand{\MI}{\mathsf I}
\newcommand{\zref}{Q_{\rm unif}}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{5\baselineskip}}
\newcommand{\proofidea}{\par\smallskip\noindent\textbf{Proof Idea.}\enspace}
\newcommand{\impact}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{\bfseries Entropy and the Recovery of Corners\\[3pt] in Liouville Quantum Triangles}
\author{Da Wu}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Erase the two weight-two corners of a Liouville quantum triangle of weights $(2,2,W)$ and unit boundary length, retaining the surface and its third corner. We study the law of the missing marks given this rooted surface. Put $\chi=\gamma^2/4$ and $\varepsilon=(2+\gamma^2-W)/\gamma^2$. As $\varepsilon\downarrow0$ at fixed $0<\gamma<2$, the cost $K$ of restoring the marks, measured by relative entropy against two independent boundary length samples, has mean $\varepsilon^{-1}+C_\gamma+o(1)$. Yet the mutual information $\mathcal M$ between the randomly labelled marks on each surface is strictly less than one bit.

We show that the deficit $\delta=\log 2-\mathcal M$ has mean asymptotic to a positive constant times $\varepsilon$, while its median is $2^{-\chi/\varepsilon+o(1/\varepsilon)}$. More precisely, $\varepsilon K$ and $-\varepsilon\log\delta$ converge jointly to $E$ and $\chi E$ for the same rate-one exponential variable $E$. The prediction error $\sqrt{\varepsilon}(-\log\delta-\chi K)$ converges to a centered Laplace law of scale $\gamma/2$. Matching upper and lower bounds locate a Gaussian field average at an intermediate boundary radius. Its random variance explains the Laplace law. The same prediction holds if we replace $K$ by the negative log length of the shorter side incident to the root.
\end{abstract}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x in {0,5.15,10.3}{
 \draw[fill=mist,draw=slate,thick] (\x,0) circle(1.05);
 \draw[slate!55] (\x-.84,-.60) .. controls (\x-.14,-.18) and (\x-.64,.62) .. (\x+.58,.83);
 \draw[slate!55] (\x-.48,-.91) .. controls (\x+.47,-.48) and (\x-.21,.19) .. (\x+.97,.36);
 \fill[ink] (\x,1.05) circle(2pt);
 \node[above] at (\x,1.08) {$W$};
}
\draw[tealref,very thick] (90:1.05) arc(90:210:1.05);
\draw[umber,very thick,dashed] (210:1.05) arc(210:317:1.05);
\draw[ink,very thick] (317:1.05) arc(317:450:1.05);
\foreach \angle in {210,317}{\fill[ink] (\angle:1.05) circle(2pt);\node at (\angle:1.36) {$2$};}
\node[tealref] at (150:1.35) {$A$};\node[umber] at (266:1.31) {$B$};\node at (30:1.34) {$C$};
\draw[->,ink] (1.64,0)--node[above]{erase} (3.78,0);
\draw[->,ink] (6.55,0)--node[above]{restore} (8.85,0);
\node at (5.15,0) [fill=mist,inner sep=2pt] {$\X$};
\begin{scope}[shift={(10.3,0)}]
\fill[tealref] (115:1.05) circle(2.6pt);
\draw[umber,very thick,fill=white] (297:1.05) circle(2.5pt);
\node at (133:1.47) {$X_1$};\node at (302:1.44) {$X_2$};
\end{scope}
\end{tikzpicture}
\caption{The same surface before and after erasure, then with a fresh conditional pair. The three arcs have quantum lengths $A,B,C$. The root and the field remain fixed. A fair coin assigns the labels on the right. The arcs are schematic.}
\label{fig:experiment}
\end{figure}

\clearpage
\begingroup
\small\setcounter{tocdepth}{2}
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@subsection{\@dottedtocline{2}{1.5em}{2.8em}}
\makeatother
\let\tocaddspace\addvspace\renewcommand{\addvspace}[1]{\tocaddspace{.42em}}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

Take a quantum disk with three marked boundary points. Erase two marks and keep the field and the third mark, which we call the root. How should one put the two points back? Once we have fixed the remaining surface, how much does the location of one missing point tell us about the other?

For a quantum triangle with two ordinary marks, the answers separate as the weight at the root increases. The conditional law of the pair becomes very expensive to approximate by two independent length samples. The dependence \emph{within} the pair, however, never exceeds one bit. We can use the first quantity to predict how closely the second approaches its upper bound.

\paragraph{Three Principal Results.}
Write $K$ for the restoration cost and $\delta_\eps$ for the deficit from one bit. Both are functions of the rooted surface. As the rescaled distance $\eps$ to the normalization threshold decreases to zero, we prove the following.
\begin{itemize}
\item \textbf{Mean deficit (Theorem~\ref{thm:oneintro}).} The deficit on a typical surface is smaller than every fixed power of the distance to the threshold. A set of rare surfaces accounts for almost all of its mean, which vanishes linearly.
\item \textbf{Restoration cost (Theorem~\ref{thm:main}).} The surface predicts the negative logarithm of the shorter side incident to the root with a bounded error in every finite moment. Its predictor $K$ has an exponential limit after rescaling.
\item \textbf{Fluctuations (Theorem~\ref{thm:fluct}).} The same exponential variable governs $-\log\delta_\eps$. After subtracting the contribution of $K$, the remaining fluctuations have a Laplace limit after rescaling. We identify where on the boundary these fluctuations arise.
\end{itemize}
Theorems~\ref{thm:prediction} and~\ref{thm:sides} quantify what is lost when one records just the short side and its label. Together they explain why the other two lengths can have a nondegenerate limiting split while contributing little additional information about the surface.

\subsection{The Surface and the Observation}
Fix $0<\gamma<2$, set $\kappa=\gamma^2$, $\chi=\kappa/4$ and write $Q=2/\gamma+\gamma/2$.
A Liouville quantum surface is a conformal equivalence class of domains equipped with a random generalized function $f$, together with the specified marks. In a chart change $\varphi$ from the new domain to the old, the new field is
$f\circ\varphi+Q\log|\varphi'|$. The boundary length $\nu_f$ is constructed by regularizing $e^{\gamma f/2}$ with the appropriate power of the cutoff. The coordinate correction makes the length of an arc independent of the chart. The quantum disk laws of \cite{DMS,AHS} describe finite-area surfaces of disk topology. Section~\ref{sec:field} gives the normalization for the law we use. For background on the relation with random maps and conformal field theory see Holden and Sun \cite{HS}.

A quantum triangle is a disk with three ordered boundary marks carrying prescribed logarithmic singularities. The weights encode their strengths. In the thick case of Ang, Sun and Yu \cite{ASY}, a weight $W>\kappa/2$ gives the boundary charge $\beta=\gamma+(2-W)/\gamma$. An ordinary boundary length insertion has charge $\gamma$, or weight two. The word \emph{ordinary} specifies a local singularity. Whether such points can be restored by independent length sampling is a question about the entire law of the surface. In Figure~\ref{fig:experiment} the other corner, of weight $W$, is the root. We consider $W\ge2$ and always use an oriented surface. The underlying measure on triangles is infinite.

\Needspace{7\baselineskip}
We fix the \emph{total} boundary length to be one, by the scaling law \eqref{eq:dis}, without any area weighting. For the resulting probability law $\Pe$ write
\begin{equation}\label{eq:eps}
 2\le W<\Wm:=2+\kappa,\qquad
 \eps=\frac{2+\kappa-W}{\kappa}.
\end{equation}
The limit $\eps\downarrow0$ always keeps $\gamma$ fixed and takes $W\uparrow2+\kappa$. Deterministic rescaling of the perimeter preserves the shares and relative entropies.

Let $\X$ denote the surface after erasure, including its field and root. Send the root to $\infty$ in $\HH$, write $m$ for normalized boundary length on $\R$, and put the other two points in increasing order $u<v$. We write $m(g)=\int g\dd m$ for the integral of a function, and similarly for other measures. The three shares are
\[
 A=m((-\infty,u)),\qquad B=m((u,v)),\qquad C=m((v,\infty)).
\]
Set $\pmin=\min(A,C)$, $\pmax=\max(A,C)$, $D=\log(1/\pmin)$ and let $J$ specify the shorter adjacent side. Ties have probability zero by the conditional density below. Thus $D$ requires the locations of the erased marks. We will estimate $D$ from $\X$ alone.

\subsection{When Can the Corners Be Restored?}
For $s\ge0$ set
\begin{equation}\label{eq:kernel}
 Z_s=\iint |v-u|^s\,m(\dd u)m(\dd v),\qquad
 \Pi_s(\dd u,\dd v)=\frac{2\one_{\{u<v\}}(v-u)^s}{Z_s}\,m(\dd u)m(\dd v)
\end{equation}
whenever $Z_s<\infty$. In particular $\Pi_0$ sorts two independent length samples. The choice of chart is immaterial. Under an affine change $z\mapsto az+b$, $a>0$, the gap power and the normalizing integral acquire the same factor $a^s$.

\begin{theorem}[Restoration]\label{thm:kernel}
For $W\ge2$ put
\begin{equation}\label{eq:theta}
 \theta=\frac{(W-2)(W+2-\kappa)}{4\kappa},\qquad
 \We=\frac{3\kappa+\sqrt{5\kappa^2-8\kappa+16}}2 .
\end{equation}
At total perimeter one the marked measure has finite mass exactly when $W<\Wm$. For $W<\We$ its projection onto $\X$ is $\sigma$-finite and the conditional law of the ordered pair is $\Pi_\theta$. We have $\Wm<\We$. For $W\ge\We$ the projection takes only the values zero and infinity and no probability kernel against it recovers the marked measure.
\end{theorem}

\proofidea The first threshold is a moment test at an ordinary corner in Section~\ref{sec:field}. For the second threshold, the two insertions in Lemma~\ref{lem:palm} become length samples. Averaging the embedding over the affine group contributes the gap power. A finite window for right Haar measure gives a disintegration on surfaces, and Lemma~\ref{lem:root} tests its normalizer at infinity.
\impact{Two Different Thresholds} At $\kappa=3$ normalization fails at $W=5$. A conditional sampling rule still exists up to, but excluding, $(9+\sqrt{37})/2$. Thus one can work with conditional distributions on an interval where the fixed-perimeter measure has infinite mass. Figure~\ref{fig:phases} shows the separation.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=2.58cm,y=.41cm, font=\sffamily\footnotesize]
\fill[mist] (0,2) rectangle (4,11);
\fill[sand] (0,2) -- plot[domain=0:4,samples=100] (\x,{(3*\x+sqrt(5*\x*\x-8*\x+16))/2}) -- (4,2) -- cycle;
\fill[mint] (0,2) -- (4,6) -- (4,2) -- cycle;
\foreach \i in {2,4,6,8,10} {\draw[white,line width=.8pt] (0,\i)--(4,\i); \node[left,slate] at (0,\i) {\i};}
\foreach \i in {0,1,2,3,4} {\node[below,slate] at (\i,2) {\i};}
\draw[slate] (0,11)--(0,2)--(4,2);
\draw[tealref,very thick] (0,2)--(4,6);
\draw[umber,very thick] plot[domain=0:4,samples=100] (\x,{(3*\x+sqrt(5*\x*\x-8*\x+16))/2});
\draw[ink,densely dashed] (3,2)--(3,11);
\fill[tealref] (3,5) circle (2pt);
\fill[umber] (3,7.54138) circle (2pt);
\node[left,tealref,fill=white,inner sep=2pt] at (2.95,5.38) {$5$};
\node[left,umber,fill=white,inner sep=2pt] at (2.95,8.03) {$7.541\ldots$};
\node[slate,align=left,anchor=west] at (.20,9.08) {No probability kernel\\for restoring the pair};
\node[umber,align=center] at (3.53,6.85) {Kernel\\only};
\node[tealref] at (2.12,2.89) {Probability law};
\node[above] at (0,11) {$W$};
\node[below] at (2,1.22) {$\kappa=\gamma^2$};
\end{tikzpicture}
\caption{At the lower line the total mass becomes infinite. At the upper curve the probability kernel ceases to exist. Each boundary belongs to the region above it. The dashed line gives $\kappa=3$. Only $0<\kappa<4$ is included.}
\label{fig:phases}
\end{figure}

\subsection{The Mean Deficit from One Bit}
All logarithms are natural. Write $\KL(P\Vert R)=\int\log(\dmu P/\dmu R)\dd P$ when $P\ll R$ and take the value $+\infty$ otherwise. For random variables $U,V$ write $\MI(U;V)$ for relative entropy against the product of their marginals. Conditional mutual information averages the corresponding relative entropies of conditional laws.

For each fixed $\X$, randomly label the two points sampled under $\Pi_s$ using an independent fair coin. The joint law of $X_1,X_2$ and its common marginal are
\[
 P_s(\dd x,\dd y)=\frac{|x-y|^s}{Z_s}m(\dd x)m(\dd y),\qquad
 n_s(\dd x)=\frac{D_s(x)}{Z_s}m(\dd x),\quad
 D_s(x)=\int|x-y|^s m(\dd y).
\]
One bit is $\log2$ in our units. Write
\[
 \mathcal M_s(m)=\KL(P_s\Vert n_s^{\otimes2}),\qquad
 \mathcal M=\mathcal M_\theta(m),\qquad \delta_\eps=\log 2-\mathcal M.
\]
The densities make $\mathcal M$ a measurable function of the erased surface. Its mean is the conditional mutual information of the marks given $\X$, using their length quantiles or any measurable representative of $\X$. The labelling matters. At $W=2$ the randomly labelled marks are independent at fixed surface, whereas sorting creates dependence.

\begin{theorem}[Mean Deficit from One Bit]\label{thm:oneintro}
Under \eqref{eq:eps} we have $0\le\mathcal M<\log2$ almost surely. As $\eps\downarrow0$ there exists a constant $c_\gamma^{\rm bit}\in(0,\infty)$ such that
\begin{equation}\label{eq:rate}
 \Ee\delta_\eps=c_\gamma^{\rm bit}\eps+o(\eps),
 \qquad
 \frac{\delta_\eps}{\eps^N}\longrightarrow0
 \quad\text{in probability for each fixed }N>0.
\end{equation}
The constant is given by \eqref{eq:bitconstant}. In particular $\mathcal M\to\log 2$ in probability and in $L^1$.
\end{theorem}

\proofidea The gap power is a metric for $0<\theta\le1$. Theorem~\ref{thm:metric} gives the one-bit bound and characterizes equality. Test whether each point is near a given corner. Lemmas~\ref{lem:binary} and~\ref{lem:regions} bound the deficit by the error of this test. Lemma~\ref{lem:mixed} controls the singular mass jointly with the rest of the field. Proposition~\ref{prop:bitdom} then permits integration at the endpoint, even for small powers of the deficit.

\impact{What a Typical Sample Misses} With high probability a fresh pair has one point near the corner and the other outside its neighborhood. Which label is near the corner is almost a fair coin. This accounts for the full limiting dependence. For fixed $0<q<1$ the $q$-quantile of the deficit is at most $\exp(-c_q/\eps)$ for some $c_q>0$ and small $\eps$, by \eqref{eq:smalltail}. Theorem~\ref{thm:fluct} below determines the exact exponential rate. The mean deficit can be approximated to arbitrary relative accuracy by integrating on events of probability of order $\eps$. Corollary~\ref{cor:rare} identifies such events from the erased surface itself and gives a first-order formula for the variance.

\subsection{Restoration Cost and the Short Side}
For the actual pair define the log likelihood $\I$ and its mean $K$ at fixed $\X$ by
\begin{equation}\label{eq:info}
 \I=\theta\log(v-u)-\log Z_\theta,\qquad
 K=\KL(\Pi_\theta\Vert\Pi_0)=\theta\psi'(\theta)-\psi(\theta),
 \quad\psi(s)=\log Z_s .
\end{equation}
At $\theta=0$ use $\I=K=0$. Random labelling preserves the cost because the same coin occurs under both laws. Factoring the likelihood in the labelled experiment gives
\begin{equation}\label{eq:decomp}
 K=\KL(P_\theta\Vert m^{\otimes2})
   =2\KL(n_\theta\Vert m)+\mathcal M .
\end{equation}
This separates the cost of changing the marginals from the cost of their dependence. By Theorem~\ref{thm:oneintro} only the first term on the right can diverge.

\begin{theorem}[Restoration Cost and the Short Side]\label{thm:main}
Under \eqref{eq:eps}, there exist $\eps_0,c>0$ depending only on $\gamma$ such that
\begin{equation}\label{eq:exp}
 \sup_{0<\eps<\eps_0}\Ee\exp\{c(|K-D|+|\I-D|)\}<\infty .
\end{equation}
For $E$ a rate-one exponential variable,
\begin{equation}\label{eq:main}
 \eps(K,\I,D)\ \Longrightarrow\ (E,E,E),\qquad
 \Ee K=\Ee\I=\eps^{-1}+C_\gamma+o(1),\qquad
 \Ee D=\eps^{-1}+O(1).
\end{equation}
Convergence holds for all positive absolute moments and their mixed products. The finite constant $C_\gamma$ is given by \eqref{eq:c2}. Furthermore $\Ee(D-K)$ converges to a finite value strictly larger than $\log 2$.
\end{theorem}

\proofidea Before the perimeter is fixed, the pinned field has a random total length $L$. Proposition~\ref{prop:pole} isolates a pole of its moment as a function of the order while holding the field charge fixed. Lemma~\ref{lem:transfer} compares $D$ with $\log L$ and controls the gap moment at neighboring exponents. Convexity then puts $K$ and $\I$ within a bounded error of the same $\log L$, with exponential tails. Proposition~\ref{prop:conc} identifies the marked disk left by reweighting the concentrated measure. This gives the finite correction in Section~\ref{sec:gap}.
\impact{Estimating a Hidden Length} The surface alone gives the estimator $e^{-K}$ for the unobserved short share. By \eqref{eq:exp} its multiplicative error is in $[e^{-t},e^t]$ except with probability at most $C e^{-ct}$, uniformly near the threshold. Moreover \eqref{eq:decomp} and Theorem~\ref{thm:oneintro} give
\begin{equation}\label{eq:margcost}
 \Ee\KL(n_\theta\Vert m)=\frac1{2\eps}+\frac{C_\gamma-\log2}{2}+o(1).
\end{equation}
Thus the divergence comes from the two marginal distributions. We next ask how much of the restoration cost can be avoided by learning the distribution of the lengths alone. Theorem~\ref{thm:fluct} will return to $K$ as a predictor of $\delta_\eps$.

\subsection{What the Surface Predicts About the Lengths}
The pair $T=(A,C)$ records all three shares. Under $\Pi_0$ it has law $\zref$ with density $2$ on $a',c'>0$, $a'+c'<1$, independently of the surface. Use $\mathsf P$ for the actual joint law at $\eps$ and subscripts for its marginals.

\begin{theorem}[Information in the Lengths]\label{thm:prediction}
As $\eps\downarrow0$, each of
\[
 \MI(\lfloor K\rfloor;\lfloor D\rfloor),\qquad \MI(K;D),\qquad
 \MI(\X;T)
\]
equals $\log(1/\eps)+O(1)$. If $\imath=\log(\dmu\mathsf P_{\X,T}/\dmu(\mathsf P_{\X}\otimes\mathsf P_T))$ denotes the log density evaluated at the observed data, then
\begin{equation}\label{eq:pointwise}
 \Ee|\imath-\log(1/\eps)|=O(1),\qquad
 \KL(\mathsf P_T\Vert\zref)=\eps^{-1}-\log(1/\eps)+O(1).
\end{equation}
\end{theorem}

\proofidea The relative-entropy chain rule separates the ordinary sampling cost into information and a marginal cost. A comparison density proportional to $\pmin^{\eps-1}$ gives the upper bound. For the lower bound the pole estimate gives a uniform small-interval bound for $\log L$ in Lemma~\ref{lem:smallball}. Integer rounding loses only a bounded amount of information.
\impact{A Sampling Rule Without the Field} Suppose a predictor can use any fixed law of the side shares. The smallest expected relative entropy paid by ignoring the surface is $\MI(\X;T)$. The explicit density in Section~\ref{sec:prediction} attains this optimum up to a bounded additive error. Corollary~\ref{cor:calibration} gives the precise cost of using a parameter off by a fixed factor $t$, an extra $t-1-\log t$ nats in the limit. For $\kappa=3$ the cost of using ordinary length is $3/(5-W)+O(1)$, while the optimal cost grows only as $\log(3/(5-W))+O(1)$.

\subsection{Which Side Carries the Information?}
Let $Y=(\X,\pmin,J)$, let $Z=\pmax$ and let $\U$ denote uniform probability on $[0,1]$. Use $\|P-R\|_{\TV}=\sup_F|P(F)-R(F)|$. Write $S=-A\log A-B\log B-C\log C$ and $h_2(x)=-x\log x-(1-x)\log(1-x)$ with $0\log0=0$.

\begin{theorem}[The Surviving Sides]\label{thm:sides}
For some $d\in(0,1)$, $\Ee\pmin^d=O(\eps)$. Each of the three quantities
\begin{equation}\label{eq:tv}
 \|\mathsf P_{Y,Z}-\mathsf P_Y\otimes\U\|_{\TV},\qquad
 \KL(\mathsf P_{Y,Z}\Vert\mathsf P_Y\otimes\U),\qquad \MI(Y;Z)
\end{equation}
is bounded above and below by positive multiples of $\eps$ for small $\eps$. With independent $E\sim{\rm Exp}(1)$, $U\sim\U$ and a fair side label $J_0$,
\[
 (\eps K,\eps D,\pmin,\pmax,B,J)
 \ \Longrightarrow\ (E,E,0,U,1-U,J_0).
\]
Also $S\Longrightarrow h_2(U)$ and $\Ee S=1/2+O(\eps)$.
\end{theorem}

\proofidea In Proposition~\ref{prop:grid} we represent the fractional gap power by the probability of separation on a shifted grid, mixed over scales. On each grid the conditional larger share is uniform on an explicit interval. We estimate the entropy loss directly. For the lower bounds use the rare event that both adjacent sides have macroscopic length.
\impact{A Nearly Sufficient Observation} Knowing the shorter share and which side it is loses at most order $\eps$ of the information about the surface. Indeed
\[
 0\le\MI(\X;T)-\MI(\X;\pmin,J)
 =\MI(\X;Z\mid\pmin,J)\le\MI(Y;Z)=O(\eps).
\]
A matching lower bound for this conditional difference remains open here. At $W=2$ all three spacings have the uniform Dirichlet law, independent of $\X$, and $\Ee S=5/6$ by integrating $-3x\log x$ against $2(1-x)\dd x$. Even near the threshold, Shannon entropy of the three shares stays bounded. The divergent quantities above compare probability laws.

\subsection{The Joint Law of the Cost and the Deficit}
Theorem~\ref{thm:oneintro} leaves a basic question unanswered. How small is the deficit on a typical surface? Let
\[
 \mathcal A_\eps=-\log\delta_\eps=-\log(\log 2-\mathcal M).
\]
Both $\mathcal A_\eps$ and $K$ are functions of $\X$. The following result gives their joint limit at two scales. The first two coordinates have the same source of randomness. The third measures the part that remains after using $K$.

\begin{theorem}[Exponential Scale and Laplace Fluctuations]\label{thm:fluct}
Fix $0<\gamma<2$ and use \eqref{eq:eps}. Let $E$ be exponential of rate one and let $N$ be a standard Gaussian independent of $E$. As $\eps\downarrow0$,
\begin{equation}\label{eq:fluct}
 \left(\eps K,\ \eps\mathcal A_\eps,\
          \sqrt\eps\,(\mathcal A_\eps-\chi K)\right)
 \ \Longrightarrow\ \left(E,\ \chi E,\ \sqrt{2\chi E}\,N\right)
\end{equation}
with convergence of all positive absolute moments and their mixed products. The last coordinate has a centered Laplace limit of scale $\sqrt{\chi}=\gamma/2$. In particular, for every $t>0$,
\begin{equation}\label{eq:window}
 \Pe\!\left\{e^{-\chi K-t/\sqrt\eps}\le\delta_\eps
             \le e^{-\chi K+t/\sqrt\eps}\right\}
   \longrightarrow 1-e^{-t/\sqrt\chi}.
\end{equation}
For the lower $q$-quantile $\mathfrak q_\eps(q)=\inf\{y:\Pe(\delta_\eps\le y)\ge q\}$,
\begin{equation}\label{eq:quantile}
 -\eps\log \mathfrak q_\eps(q)\longrightarrow\chi\log(1/q),
 \qquad 0<q<1.
\end{equation}
\end{theorem}

\proofidea The pole of the perimeter moment predicts the scale of $K$. To find the deficit we need a second radius. In \eqref{eq:gen} a shifted geometric depth $T$ generates most of the boundary mass near one corner. At depth close to $(1-\chi)T$ a binary test separates a fresh pair with small error. The difficulty is to prove a matching lower bound. Lemma~\ref{lem:far} counts pairs with both endpoints far from the corner relative to the mean distance. Lemma~\ref{lem:profile} locates enough such pairs in a shell near this second radius. The upper and lower bounds retain the same Gaussian average there. After rescaling, its variance is asymptotically proportional to the exponential variable in \eqref{eq:fluct}, which gives the Laplace law upon mixing.

\impact{Predicting a Typical Deficit} The median is $2^{-\chi/\eps+o(1/\eps)}$ even though the mean has order $\eps$. At $\gamma=\sqrt2$, for example, the leading median exponent is $-1/(2\eps)$ in base two. Using $K$ gives the sharper interval \eqref{eq:window} with limiting coverage $90\%$ at $t=\sqrt\chi\log 10$. For every fixed $c>0$ the lower bound $\delta_\eps\ge c e^{-\chi K}$ holds with probability tending to only $1/2$. Figure~\ref{fig:twolaws} compares the two scales.

\impact{Prediction from Length Data} Suppose the field is unavailable but the three side lengths are recorded. By Theorem~\ref{thm:main}, one can replace $K$ by $D=-\log\pmin$ throughout \eqref{eq:fluct} and \eqref{eq:window}. Thus the short side predicts the deficit at the same precision. In fact the standardized error $(\mathcal A_\eps-\chi D)/\sqrt{2\chi D}$ tends to a standard normal independent of the limiting scaled depth. Section~\ref{sec:fluct} gives the argument in \eqref{eq:student} and compares the two prediction intervals.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=1.22cm,y=2.22cm]
 \node at (2.14,1.37) {$\eps\mathcal A_\eps/\chi$};
 \fill[mint] (0,0) -- plot[domain=0:0.693147,samples=30] (\x,{exp(-\x)}) -- (.693147,0) -- cycle;
 \draw[slate,->] (0,0)--(4.58,0) node[right] {$x$};
 \draw[slate,->] (0,0)--(0,1.16);
 \draw[tealref,very thick] plot[domain=0:4.25,samples=60] (\x,{exp(-\x)});
 \draw[tealref,dashed] (.693147,0)--(.693147,.5);
 \node[below] at (0,0) {$0$};
 \node[below] at (.693147,0) {$\log2$};
 \node[left] at (0,1) {$1$};
 \node[tealref] at (2.38,.73) {$e^{-x}$};
 \node at (2.36,.4) {half below $\log2$};
\end{scope}
\begin{scope}[shift={(10.63,0)},x=.68cm,y=4.44cm]
 \node at (0,.685) {$\sqrt{\eps/\chi}\,(\mathcal A_\eps-\chi K)$};
 \fill[sand] (-2.302585,0) -- plot[domain=-2.302585:2.302585,samples=81] (\x,{.5*exp(-abs(\x))}) -- (2.302585,0) -- cycle;
 \draw[slate,->] (-4.28,0)--(4.28,0) node[right] {$x$};
 \draw[slate,->] (0,0)--(0,.58);
 \draw[umber,very thick] plot[domain=-4:4,samples=111] (\x,{.5*exp(-abs(\x))});
 \foreach \z in {-1,1}{\draw[umber,dashed] ({\z*2.302585},0)--({\z*2.302585},.12);}
 \node[below] at (0,0) {$0$};
 \node[below] at (-2.302585,0) {$-\log10$};
 \node[below] at (2.302585,0) {$\log10$};
 \node[umber] at (2.36,.39) {$\tfrac12 e^{-|x|}$};
 \node at (-2.42,.25) {central $90\%$};
\end{scope}
\end{tikzpicture}
\caption{Limiting densities in Theorem~\ref{thm:fluct}. Half the exponential mass lies to the left of $\log2$ (left). The central $90\%$ of the Laplace law lies between $-\log10$ and $\log10$ (right). The two limits share the same random depth and are dependent.}
\label{fig:twolaws}
\end{figure}

\begin{table}[!ht]
\centering\small
\caption{Six quantities on one triangle near $W=2+\kappa$. The first four rows summarize Theorems~\ref{thm:oneintro}, \ref{thm:main} and~\ref{thm:fluct}. The last two describe the side lengths. All logarithms are natural.}
\label{tab:rates}
\begin{tabular}{@{}p{.36\linewidth}p{.29\linewidth}p{.27\linewidth}@{}}
\toprule
Question & Quantity & Leading behavior\\
\midrule
Mean deficit & $\Ee\delta_\eps$ & $c_\gamma^{\rm bit}\eps+o(\eps)$\\
Cost of ordinary restoration & $\Ee K$ & $1/\eps+C_\gamma+o(1)$\\
Typical deficit & $\eps\mathcal A_\eps$ & limit in law $\chi E$\\
Error after using the cost & $\sqrt\eps(\mathcal A_\eps-\chi K)$ & limit in law $\sqrt{2\chi E}\,N$\\
Value of observing the field & $\MI(\X;T)$ & $\log(1/\eps)+O(1)$\\
Dependence of the larger share & $\MI(Y;Z)$ & order $\eps$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to Earlier Work}
\paragraph{Surfaces and Insertions.}
The conformal covariance of Liouville area and length goes back to Duplantier and Sheffield \cite{DS}. Duplantier, Miller and Sheffield \cite{DMS} develop quantum disks and wedges as marked surfaces. In conformal welding the marks specify arcs whose quantum lengths must match \cite{AHS}. This is one reason to ask how their conditional law changes on forgetting them. Ang, Sun and Yu \cite[Definitions 2.5 and 2.17]{ASY} introduce quantum triangles and relate them to flow lines. Their Proposition 2.23 concerns the length of one prescribed side. Sun and Yu \cite[(4.6)]{SY} disintegrate the triangle measure over the three arc lengths for welding. Here we fix their sum, erase two of the endpoints and ask for the conditional law of all three lengths given the remaining surface. These operations retain different information.

In the author's work on SLE bubbles \cite[(6.3)]{Wu} and the revised thesis \cite[(5.3)]{Thesis}, a pair density is computed in a chart where the two points straddle a root at zero. Inversion gives the power in \eqref{eq:kernel} on that sector, up to a constant. Section~\ref{sec:kernel} derives the full conditional law on the affine quotient and checks its two endpoints. Inverse-area erasure of a bulk point in \cite[Proposition 6.4]{Wu} and \cite[Proposition 5.1.4]{Thesis} uses a different measure. The numbering in both citations is that of the revised arXiv texts. In the notation of \eqref{eq:params} the test there is $\theta<2b$, whereas the present boundary-pair test is $\theta<b$.

\paragraph{A Pole and the Variables It Leaves Out.}
R\'emy and Zhu \cite[(1.17)--(1.18), (1.22), Lemma 1.9 and Proposition 1.10]{RZ} give the boundary three-point moment, its leading singularity for two equal charges, and a two-sided local tail expansion. For charges $(\gamma,\gamma,\beta)$ with $\beta\le\gamma$, their moment bound (1.17) reduces to $p<r$ in Table~\ref{tab:laws}. Thus the lower threshold in Figure~\ref{fig:phases} is the familiar moment threshold. Our direct proof also treats divergence at equality. Ang, R\'emy, Sun and Zhu \cite{ARSZ} identify the general boundary structure constants, which describe joint area and boundary-length observables. We use the pole as a benchmark in Section~\ref{sec:comparison}. In particular for nonintegral $4/\kappa-1$, the limiting length transform determines the weak limit of the lengths already. The conditional law \emph{given the erased surface}, the information difference in \eqref{eq:pointwise} and the deficit in \eqref{eq:rate} require the coupling to that surface. The proof keeps the field under a diverging perimeter bias and controls errors uniformly as the moment order varies independently of the charge.

The localization behind the pole has a broader history. Rhodes and Vargas \cite{RV2} relate the planar tail to a reflection coefficient, and Wong \cite[Theorem 1.1]{Wong} treats the tail of regular weighted masses in arbitrary dimension. Huang \cite[Theorem 2]{Huang} studies mixed moments of bulk and boundary chaos through quotients. Huang and Liu \cite{HL} use localization for bulk tails in the exact scale-invariant case. Our mixed estimate involves boundary length alone. We need control up to a pole with a singular weight, while retaining an inverse mass on a regular arc. At this pole we also ask what remains of the field once the dominant singularity is removed. Although the limiting marked disk already appears in \cite[Remark 2.19]{ASY}, Proposition~\ref{prop:conc} identifies how it arises jointly with an independent exponential scale.

\paragraph{Information and Geometry.}
We use the chain rule and data processing for relative entropy on standard Borel spaces, as in \cite{Gray}. In our setting the log likelihood depends on the Euclidean gap in a root chart, but the data $T$ are measured in quantum length. The change between the two is random. The metric estimate in Section~\ref{sec:metric} applies beyond random geometry. Its proof only needs an averaged triangle inequality. The estimates showing how the quantum triangle approaches its extremal value depend on the geometry.

\paragraph{The Source of the Fluctuations.}
The normal mixture giving the Laplace distribution is classical \cite{AM}. In Theorem~\ref{thm:fluct} we identify a Gaussian average in the logarithm of an information deficit. Its depth is a fixed fraction of the depth producing the large perimeter, to leading order. The leading pole identifies a length scale, but says nothing by itself about the location of this intermediate average or about the joint limit with $K$. In particular, a marginal limit for $K$ would still allow the error in predicting $\mathcal A_\eps$ to be of order $\eps^{-1}$. The matching inequalities \eqref{eq:du} and \eqref{eq:dl} bring that error down to order $\eps^{-1/2}$ and identify its law. We use the classical exponential martingale bound \cite{HRMS} to compare the random cut with a deterministic depth after conditioning on the generating index.

\begin{table}[!ht]
\centering\small
\caption{Parameters and probability laws. We vary the real order $q$ or the complex order $z$ at a fixed charge when taking derivatives.}
\label{tab:laws}
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$\chi=\kappa/4$, $a=1-\chi$ & Boundary variance parameter and drift at an ordinary corner\\
$r=a/\chi$, $p=r-\eps$ & Pole order and sampling exponent\\
$\beta=\gamma\eps$, $\theta=1-\Delta_\beta$ & Root charge and power of the gap\\
$\PP$, $\EE$ & Unweighted Gaussian field with a fixed additive normalization\\
$\Pe$, $\Ee$ & Triangle law at perimeter one, obtained by weighting by $L^p$\\
$\Pi_s$, $P_s$ & Ordered pair and randomly labelled pair at fixed surface\\
$K$, $D$ & Restoration cost given the surface and observed negative log short share\\
$\delta_\eps$, $\mathcal A_\eps$ & Deficit from one bit in nats and its negative logarithm\\
$\mathsf P$, $\zref$ & Joint observation law and reference law of the adjacent lengths\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Reading Guide.} Tables~\ref{tab:rates} and~\ref{tab:laws} collect the scales and notation. For the three principal results, read Sections~\ref{sec:metric}--\ref{sec:bitrate}, followed by Sections~\ref{sec:residual} and~\ref{sec:fluct}. The one-bit inequality is independent of the construction of quantum surfaces. Sections~\ref{sec:field}--\ref{sec:kernel} identify the experiment and Sections~\ref{sec:mixed}--\ref{sec:intrinsic} supply the shared estimates. Section~\ref{sec:bitrate} treats exceptional surfaces. Section~\ref{sec:residual} identifies the finite correction and gives the sampling identity needed in Section~\ref{sec:fluct} for typical surfaces. Sections~\ref{sec:prediction}--\ref{sec:split} on predicting lengths can be read separately after Section~\ref{sec:intrinsic}. Section~\ref{sec:comparison} compares length transforms.

\section{One Bit for Sampling by Distance}\label{sec:metric}
Let $m$ be a Borel probability on a separable metric space $(S,d)$. Suppose the mean distance $Z=\int d\dd m^{\otimes2}$ is positive and finite. Bias two independent points by their distance. Write
\[
 P(\dd x,\dd y)=\frac{d(x,y)}Z m(\dd x)m(\dd y),\qquad
 D_x=\int d(x,w)\dd m(w),\qquad n(\dd x)=\frac{D_x}Z m(\dd x).
\]
The mean distance function is finite everywhere by the triangle inequality and finiteness at some point. It is strictly positive because $m$ is not concentrated at one point. Both marginals equal $n$.

\begin{theorem}[One Bit]\label{thm:metric} The mutual information $\MI=\KL(P\Vert n^{\otimes2})$ is at most $\log 2$. Equality holds exactly when $m$ is supported on two points of positive mass. This applies to $|x-y|^s$ on $\R$ for $0<s\le1$, since subadditivity makes it a metric.
\end{theorem}

\begin{proof}
Under $P$ the likelihood $f=\dmu P/\dmu n^{\otimes2}$ satisfies almost surely
\[
 0<f(x,y)=\frac{Z d(x,y)}{D_xD_y}\le \frac Z{D_x}+\frac Z{D_y}.
\]
Indeed average the triangle inequality over a third point. Both terms on the right have expectation one by the marginal formula. Thus $\EE_P f\le2$. The positive part of $\log f$ is integrable by this estimate, and the negative part by $-t\log t\le1/e$ for $0<t\le1$ under $n^{\otimes2}$. Jensen gives the result. More precisely,
\begin{align*}
 \log 2-\MI
 &=\EE_P\left[\frac f2-1-\log\frac f2\right]\\
 &\quad+\frac12\iint\frac{d(x,y)(D_x+D_y-d(x,y))}{D_xD_y}
                     \dd m(x)\dd m(y).
\end{align*}
For this identity, note that integration of $d(x,y)/D_x$ against $m^{\otimes2}$ gives one, and likewise for $D_y$. Thus the second line of the right hand side is $1-\EE_P f/2$. Both terms are nonnegative. We will use the first one for a sharp bound on typical surfaces and the second to control the exceptional ones in Section~\ref{sec:fluct}. If the second vanishes, then for $m^{\otimes3}$-almost every triple with $x\ne y$ one has $d(x,y)=d(x,w)+d(w,y)$. Apply this to all permutations. Three distinct points cannot satisfy all three equalities, so three independent samples are almost surely never all distinct. In a separable metric space three distinct support points would have disjoint positive-mass neighborhoods, a contradiction. The measure gives its support full mass by second countability. Conversely any two-point law with both masses positive gives a uniform law on the two off-diagonal pairs and $\MI=\log 2$.
\end{proof}

For $0<\theta<1$, apply this theorem to the diffuse boundary probability on the line. At $\theta=0$ the marks before sorting are independent. Theorem~\ref{thm:kernel} and the strict moment margin proved in Lemma~\ref{lem:root} ensure that \eqref{eq:info} is finite, using a small positive power to control the logarithm at infinity and boundedness of $t^\theta|\log t|$ near zero for $\theta>0$. The bound in Theorem~\ref{thm:oneintro} follows. Formula~\eqref{eq:decomp} follows by adding and subtracting the two marginal log densities. Their integrability also follows by data processing from finiteness of the joint relative entropy.

\section{Fields and Fixed Perimeter}\label{sec:field}
\subsection{Conventions}

Write $l(z)=\log\max(1,|z|)$, and set
\begin{align}
 \chi&=\kappa/4,\quad a=1-\chi,\quad r=a/\chi,\quad Q=2/\gamma+\gamma/2,\notag\\
 \beta&=\gamma+(2-W)/\gamma=\gamma\eps,\quad
 \Delta_\beta=\tfrac{\beta}{2}(Q-\tfrac{\beta}{2}),\quad
 b=\tfrac{\gamma}{2}(Q-\beta)=1+\chi-2\chi\eps .\label{eq:params}
\end{align}
Thus $\theta=1-\Delta_\beta=1-(1+\chi)\eps+\chi\eps^2$. For $W\ge\Wm$ we still write $\eps=(2+\kappa-W)/\kappa$, but the probability law $\Pe$ is used only when $\eps>0$. All three charges are below $Q$.

Under $\PP$ let $h$ be the free-boundary Gaussian free field on $\HH$, pinned to have zero average on the unit semicircle. Its covariance is
\begin{equation}\label{eq:cov}
 G(z,w)=-\log|z-w|-\log|z-\bar w|+2l(z)+2l(w).
\end{equation}
Use the boundary length convention $\nu_f(\dd x)=\lim_{\delta\to0}\delta^\chi
e^{\gamma f_\delta(x)/2}\dd x$, with semicircle averages and local weak convergence in probability. On regular arcs the length for $h$ equals $e^{2\chi l(x)}$ times the Wick-normalized chaos. Indeed
$\Var h_\delta(x)=-2\log\delta+4l(x)+o(1)$ uniformly on compacts. A deterministic continuous shift $f$ multiplies length by $e^{\gamma f/2}$. For finitely many logarithmic singularities use this rule off the marked points and give the points themselves zero mass. Finiteness near them is checked below.

We use standard subcritical Gaussian multiplicative chaos (GMC) facts \cite{ASY,RZ,RV,Ber}. On a regular bounded interval of positive length the measure is diffuse with full support, with all negative moments of its mass and all positive moments of order $q<1/\chi$. The regularized masses on compact intervals have bounded moments for $1<q<1/\chi$. To see the normalization in these facts, the boundary covariance has log coefficient two, so the one-dimensional chaos parameter is $\gamma/\sqrt2$. For the cutoff bound the semicircle covariance is $2\log(1/(|x-y|\vee\delta))+O(1)$ on a fixed compact. This follows by averaging the logarithms, first on one circle. The same estimate holds for a smooth boundary convolution at scale $\delta$. A spatially constant independent Gaussian of bounded variance corrects the upper covariance difference in Kahane comparison \cite[Theorem 2.1]{RV}. Equivalently one may compare to the standard scale decomposition with covariance
$2\int_1^{1/\delta}(1-t|x-y|)_+\,\dmu t$.
Its cutoff masses are conditional expectations of the limiting subcritical mass. The positive and negative moment estimates of \cite[Theorems 2.11 and 2.12]{RV} apply, with comparison in both directions for the limiting masses. All deterministic continuous factors used on such arcs are bounded above and away from zero.

\subsection{The Pinned Triangle and Its Mass}

Fix $x_1=-1/2$, $x_2=1/2$. Put $\lambda=\gamma+\beta/2-Q$ and
\begin{equation}\label{eq:phi}
 \phi_\beta(z)=h(z)+2\lambda l(z)-\gamma\log|z-x_1|-\gamma\log|z-x_2|,
 \qquad \nu=\nu_{\phi_\beta},\quad L=L_\beta=\nu(\R).
\end{equation}
Up to a finite positive constant depending on the weights, the marked triangle in this chart is $\phi_\beta+c$ under $\PP(\dd h)e^{\lambda c}\dd c$. This follows from the field construction in \cite[Definitions 2.5 and 2.17]{ASY}, in the normalization of their (2.22) after translation. The affine calculation in Section~\ref{sec:kernel} also verifies the change of pin. We reserve $L$ for the length \emph{before} adding $c$.

Here are two useful shell computations. Around $x_i$, at radius $e^{-t}\le1/8$, the variable $G_{it}=(\gamma/2)h_{e^{-t}}(x_i)$ has variance $2\chi t$. Subtract the semicircle average from $h(x_i+e^{-t}\,\cdot\,)$ in the unit half-disk. The resulting field is independent of the average and has the original pinned law there. This follows by averaging \eqref{eq:cov}, since the covariance with the average is $2t$ throughout the smaller half-disk. The shell
$e^{-t-1}<|x-x_i|\le e^{-t}$ therefore has length
\begin{equation}\label{eq:shell}
 e^{G_{it}-at} Y_{it}.
\end{equation}
Here $Y_{it}$ is independent of $G_{it}$, and its positive moments below $1/\chi$ and its negative moments are uniformly bounded. The factor $e^{-at}$ combines $e^{-(1+\chi)t}$ from the length prescription with $e^{2\chi t}$ from the charge. The other insertion has a bounded factor. Hence for $0<q<1/\chi$ the shell moment is bounded by $C_q e^{(\chi q^2-aq)t}$.

For completeness this convention at a finite insertion also agrees with taking the cutoff before restricting away from the insertion. Fix $0<v<\min(1,r)$ and $0<\delta\le R_0\le1/8$. On a shell of outer radius $\rho\in[\delta,R_0]$ about $x_i$, the regularized insertion factor is at most $C\rho^{-2\chi}$, by the circle mean of the logarithm. Regress on the average at radius $2\rho$, so all cutoff semicircles lie in that half-disk. After rescaling, the unweighted regularized mass has uniformly bounded first moment by the variance formula, hence bounded $v$th moment. The same calculation as in \eqref{eq:shell} bounds the original shell's $v$th moment by $C\rho^{av-\chi v^2}$. On the innermost ball of radius $\delta$ use $\rho=\delta$ and the cutoff insertion factor $\delta^{-2\chi}$. Summing geometric shells down to that scale gives a bound $C R_0^{av-\chi v^2}$ tending to zero uniformly in the cutoff. This rules out an extra atom in the local weak limit.

For the exterior $e^j<|x|\le e^{j+1}$, $j=0,1,\ldots$, the corresponding expression is
\begin{equation}\label{eq:outer}
 e^{\sqrt{2\chi}\,\mathcal B_j-bj}\,Y^\infty_j .
\end{equation}
Indeed $h_{e^j}(0)/\sqrt2=\mathcal B_j$ has the law of standard Brownian motion at integer times. On the exterior of the unit semicircle the field $h(e^j\,\cdot\,)-h_{e^j}(0)$ has the pinned law independently of the subtracted average, again by \eqref{eq:cov}. The two factors $|y-e^{-j}x_i|^{-2\chi}$ on $1<|y|\le e$ are uniformly bounded above and below. The exponent is
$1+\chi+\gamma(\beta-2Q)/2=-b$.
The same moment bounds hold for $Y^\infty_j$ as in \eqref{eq:shell}, uniformly for $\beta$ in compact subsets of $(-\infty,Q)$. Formula~\eqref{eq:outer} also holds for the one-root field
\begin{equation}\label{eq:one}
 \phi^\circ=h+(\beta-2Q)l,\qquad \nu^\circ=\nu_{\phi^\circ},\qquad L^\circ=\nu^\circ(\R),
\end{equation}
by removing the two factors. These statements require no independence across different radii.

Since $b\ge a>0$, summing the shell moments by subadditivity for $q\le1$ and by Minkowski for $q>1$ gives $0<L,L^\circ<\infty$ almost surely and $\EE L^q<\infty$ for $0<q<r$. For negative powers retain a regular arc. The moment at $r$ is infinite already at one ordinary vertex. Indeed, for the first $n$ disjoint shells at that vertex, each $r$th moment is bounded below by a common positive constant since $\chi r^2-ar=0$. For nonnegative $z_j$,
\[
 \Big(\sum_{j=1}^n z_j\Big)^r
 \ge \min(1,n^{r-1})\sum_{j=1}^n z_j^r .
\]
This proves divergence for every $r>0$, including $r<1$, and then for all higher orders.

Changing variables to $\ell=e^{\gamma c/2}L$ gives
\begin{equation}\label{eq:dis}
 \PP(\dd h)e^{\lambda c}\dd c
 =\frac2\gamma\,\ell^{-p-1}\dd\ell\, L^p\,\PP(\dd h),\qquad
 p=-2\lambda/\gamma=r-\eps .
\end{equation}
At perimeter one we use the image of $L^p\PP$ by $h\mapsto\phi_\beta-(2/\gamma)\log L$, retaining $x_1,x_2,\infty$. This is a nonzero $\sigma$-finite measure for each $W$ under study. The three marks determine the chart and the pinned field is recovered by subtracting the deterministic part and re-centering on the unit semicircle. The mass criterion just proved is exactly $p<r$. Under \eqref{eq:eps} the input field consequently has probability law
\begin{equation}\label{eq:bias}
 \Pe(\dd h)=\frac{L^p}{\EE L^p}\,\PP(\dd h).
\end{equation}
We use the same notation for its image on triangles. Changing $\ell$ only adds $(2/\gamma)\log\ell$ to the unit field. In particular, the probability statement at $\ell=1$ is specified by a scaling kernel, without conditioning on a null event via an unspecified version.

\section{The Conditional Pair Law}\label{sec:kernel}

We give details of the affine calculation because the stabilizer of a boundary root is non-unimodular. Using the wrong Haar measure changes the gap exponent by one. We also justify the choice of representative when the field determines the chart.

\subsection{An Insertion Identity}

Let $F^\circ$ be the law of $\phi^\circ+c$ with input $\PP(\dd h)e^{(\beta/2-Q)c}\dd c$. For $u<v$ define $F_{u,v}$ as the image of
\[
 |v-u|^{-2\chi}\PP(\dd h)e^{\lambda c}\dd c
 \quad\text{by}\quad
 (h,c)\longmapsto h+2\lambda l-\gamma\log|\cdot-u|-\gamma\log|\cdot-v|+c.
\]
This absorbs position-dependent additive constants into $c$.
We work on the usual standard Borel spaces of distributions and locally finite measures. Semicircle averages can be realized by limits of smooth tests, using a deterministic subsequence when a Borel version is needed.

\begin{lemma}\label{lem:palm}
As measures on fields and ordered finite marks,
\begin{equation}\label{eq:palm}
 \one_{u<v} F^\circ(\dd\phi)\nu_\phi(\dd u)\nu_\phi(\dd v)
   =\one_{u<v} F_{u,v}(\dd\phi)\dd u\dd v.
\end{equation}
\end{lemma}
\begin{proof}
Work first on two separated compact intervals, and include a compactly supported continuous cutoff in the original one-root mode $c$. In the regularized product of the two lengths apply the Gaussian change of mean. The shift in $h$ converges on smooth tests to
\[
 \tfrac\gamma2(G(\cdot,u)+G(\cdot,v))
 =2\gamma l(\cdot)-\gamma\log|\cdot-u|-\gamma\log|\cdot-v|
   +\gamma(l(u)+l(v)).
\]
The two variances, background and interaction give, in addition to $e^{\lambda c}$, the factor
\[
 e^{(\gamma(\beta/2-Q)+2\chi)(l(u)+l(v))}
 e^{\chi G(u,v)}
 = |v-u|^{-2\chi} e^{\gamma\lambda(l(u)+l(v))}.
\]
Writing $c'=c+\gamma(l(u)+l(v))$ cancels the last exponential. The cutoff is correspondingly evaluated at $c'-\gamma(l(u)+l(v))$.

For the limiting argument take bounded continuous cylinder tests on the field and continuous tests on the two intervals. On the shifted side, separatedness gives bounded interaction, so dominated convergence applies. On the other side the product masses are uniformly integrable. Indeed use the Gaussian sum field on the product of the intervals. Its covariance is bounded above by that of the sum of independent restrictions plus one common Gaussian with sufficiently large constant variance. The Wick correction for the cross interaction is bounded. Kahane comparison at any order between $1$ and $1/\chi$ bounds the moment by a constant times two regular interval moments. This proves convergence in expectation, since each approximation converges in probability. The tests determine the finite measures with cutoff. Increase the cutoffs to one and cover the ordered sector by countably many separated rectangles, disjointizing as needed.
\end{proof}

\subsection{Affine Covariance and Random Embedding}

Let $g(z)=\alpha z+\zeta$ with $\alpha>0$ and $g\bullet\phi=\phi\circ g^{-1}-Q\log \alpha$. We claim that
\begin{equation}\label{eq:affine}
 g_*F_{u,v}= \alpha^{2-\Delta_\beta} F_{gu,gv},
\end{equation}
where the pushforward uses $\bullet$. This is the covariance of two weight-one insertions and an insertion at infinity. For a direct check put
\[
 D_g(z)=\log \alpha+2l(g^{-1}z)-2l(z),\quad d_g=\text{unit semicircle average of }D_g .
\]
The covariance of $h\circ g^{-1}$ is $G(z,w)+D_g(z)+D_g(w)$. Write $G_g$ for the unit semicircle average of $h\circ g^{-1}$ and $\widetilde h=h\circ g^{-1}-G_g$. Thus $\widetilde h$ has law $\PP$, $\Var G_g=2d_g$ and $\cov(\widetilde h(z),G_g)=D_g(z)-d_g$ in the distributional sense.

In the transformed field the new constant is
$c'=c+G_g+(\gamma-\beta/2)\log \alpha+\lambda d_g$ and the new random field is $\widetilde h+\lambda(D_g-d_g)$. Changing the mode introduces the normalized Gaussian bias $e^{-\lambda G_g-\lambda^2d_g}$, which exactly removes that shift. The remaining scale power, including the gap prefactor, is
$\lambda(\beta/2-\gamma)+2\chi=2-\Delta_\beta$. This proves \eqref{eq:affine}.

Right Haar measure is $\rho(\dd g)=\dd \alpha\dd \zeta/\alpha$, since right composition by $z\mapsto az+b'$ sends $(\alpha,\zeta)$ to $(\alpha a,\zeta+\alpha b')$ with Jacobian $a$. The map $(\alpha,\zeta)\mapsto(u,v)=(\zeta-\alpha/2,\zeta+\alpha/2)$ has absolute Jacobian one and $\alpha=v-u$. Thus averaging the image of $F_{x_1,x_2}$ with its marks over $\rho$, then using \eqref{eq:palm}, yields
\begin{equation}\label{eq:embedded}
 \one_{u<v} F^\circ(\dd\phi)\,(v-u)^\theta \nu_\phi(\dd u)\nu_\phi(\dd v).
\end{equation}
In the chart of \cite{Wu} with root at zero the factor on $x<0<y$ is $(-2xy/(y-x))^{\Delta_\beta-1}$. Inversion makes it the $\theta$th power of half the gap, consistent up to a constant. The derivation above covers all $u<v$.

\subsection{Versions, Length Scaling and the Quotient}\label{ssec:quotient}

We need a single length rule on fields, valid even when the affine map and the additive constant are chosen from the sample. Almost sure agreement for each fixed map alone would leave a quantifier gap. We give a construction for the two field laws used here. For background on simultaneous covariance of boundary chaos see \cite[Theorems 4.2--4.3]{SS}. We only use fixed-map convergence from Section~\ref{sec:field}.

\paragraph{A Borel Rule for Boundary Length.}
Let $f$ have either pinned law $\phi_\beta$ or $\phi^\circ$ and write $\nu_f$ for its length as constructed on the input probability space. For each fixed affine $g(z)=\alpha z+\zeta$ and fixed $t\in\R$, the semicircle approximation for $g\bullet f+t$ at radius $\delta$ is the pushforward of the approximation for $f$ at radius $\delta/\alpha$, multiplied by $e^{\gamma t/2}$. Indeed $1+\chi-\gamma Q/2=0$. Thus we have vague convergence in probability on $\R$ to $e^{\gamma t/2}g_*\nu_f$, including at the image marks by the cutoff estimate in Section~\ref{sec:field}.

Here are details ensuring that the approximations can be read from the transformed distribution alone. Mix the two input probabilities with equal weights and, independently, take $(g,t)$ with a probability $\pi$ equivalent to $\rho(\dd g)\dd t$. Work at radii $\delta_n=2^{-n}$. At fixed radius approximate the uniform semicircle by smooth interior probability densities, first trimming its endpoints and then mollifying. Translates of these tests give Borel pairings in the field and the center. For fixed $g,t$ and center, the centered pairings converge in mean square by \eqref{eq:cov}. Indeed the direct and reflected logarithms have integrable singularities on two arcs. For the mollification, the arc mass in a ball of radius $d$ is $O_{\delta_n}(d)$ uniformly for the trimmed arcs and their translates. This bounds the integrated absolute logarithm within distance $d<1/2$ by $O_{\delta_n}(d(1+|\log d|))$, also after averaging over the translations of a mollifier. The same estimate handles the deterministic insertion logs. Continuous terms pass directly. One can take the trimmed portions to decrease to zero and the mollifier radii smaller than half the distance of the retained arc to the boundary.

Use any probability equivalent to Lebesgue measure on centers. The pairings are Cauchy in probability on the joint space by bounded convergence applied to the conditional error probabilities. An almost surely convergent subsequence, for each $n$, therefore supplies Borel circle averages for almost every center under this mixture. Their limits agree with the fixed-map averages by Fubini and uniqueness in probability. The resulting regularized measures are Borel functions of the transformed field. Use a fixed default off the set of locally finite measures.

For each of the two input laws, integrate the fixed-map convergence in probability against $\pi$, using a metric for vague convergence. Extract one further subsequence giving almost sure convergence on the mixture. Its limit, with a default on failure, is a Borel map $N$ on distributions since the space of positive Radon measures is Polish in the vague topology. Thus for almost every pinned input, for $\pi$-almost every $(g,t)$,
\[
 e^{-\gamma t/2}(g^{-1})_* N(g\bullet f+t)=\nu_f .
\]
For an arbitrary field take the $\pi$-law of the left side. On the set where it is a Dirac mass denote its unique value by $\widehat\nu_f$. Both the set and the value are Borel, by the Borel inverse of the Dirac embedding. Under $f\mapsto k\bullet f+s$, change variables $(g,t)\mapsto(gk,t+s)$. This preserves the measure class of $\pi$. Hence the set is invariant and, on it, simultaneously for all $k,s$,
\[
 \widehat\nu_{k\bullet f+s}=e^{\gamma s/2} k_*\widehat\nu_f .
\]
This rule agrees with the original lengths on both pinned laws and hence at every mode and every affine image of these good samples. We use it below. Restrict further to the invariant Borel set of finite, nonzero, diffuse lengths of full support.

\paragraph{Fixing the Length.}
Let $\phi^1_\beta=\phi_\beta-(2/\gamma)\log L$, let $(\phi^\circ)^1$ be the analogous one-root representative, and put $m^\circ=\nu^\circ/L^\circ$. Restrict \eqref{eq:embedded} to total lengths in $[1,2]$ and rescale to one. On the one-root side the analogue of $p$ is $p+2$ and the two lengths contribute $\ell^2$. The common finite positive factor $(2/\gamma)\int_1^2\ell^{-p-1}\dd\ell$ cancels. For every nonnegative Borel test $f$ this gives
\begin{align}
 &\EE\left[L^p\int f(g\bullet\phi^1_\beta,gx_1,gx_2)\,\rho(\dd g)\right]\notag\\
 &\qquad=\EE\left[(L^\circ)^{p+2}\!
    \int_{u<v} f((\phi^\circ)^1,u,v)(v-u)^\theta
      m^\circ(\dd u)m^\circ(\dd v)\right].\label{eq:unit}
\end{align}
This avoids any assumption of uniqueness of a disintegration on a null length slice.

\paragraph{A Finite Haar Window.}
For a unit field $\varphi$ let $a_\varphi$ be the increasing affine map taking $0,1$ to the $1/3,2/3$ length quantiles, respectively. Put $\pi_0\varphi=a_\varphi^{-1}\bullet\varphi$. The quantiles are distinct, finite and Borel by testing the distribution function at rational points. Thus $\pi_0$ takes values in a standard Borel slice, specified by $a_\varphi=\mathrm{id}$. Equivariance gives $a_{g\bullet\varphi}=g a_\varphi$ and $\pi_0(g\bullet\varphi)=\pi_0\varphi$. Use the same inverse map on the marks.

Let $\tau$ be the unit marked measure in this slice and $\mu$ its projection after erasure. The measure $\tau$ is nonzero and $\sigma$-finite by Section~\ref{sec:field}, since the marks recover the original chart. Take $\mathcal W=\{1\le \alpha\le e,\ 0\le \zeta\le1\}$, of right Haar mass one. In \eqref{eq:unit} use
\[
 f(\varphi,u,v)=\one_{\mathcal W}(a_\varphi)
   \Phi(\pi_0\varphi,a_\varphi^{-1}u,a_\varphi^{-1}v).
\]
Right invariance makes the left side $\tau(\Phi)$ for every nonnegative Borel $\Phi$. On the right abbreviate $\varphi=(\phi^\circ)^1$, $a'=a_\varphi$, $x=\pi_0\varphi$ and set
\[
 W_0=\one_{\mathcal W}(a')(L^\circ)^{p+2},\qquad
 w=\tfrac12 W_0 Z_\theta(m^\circ),
\]
with $0\cdot\infty=0$. Taking tests of the rooted field alone gives
$\mu(D)=\EE[w\one_{\{x\in D\}}]$ for every Borel $D$.

If $Z_\theta(m^\circ)<\infty$ almost surely, normalize the ordered integral \emph{before} projecting. Its factor is $Z_\theta(m^\circ)/2$ by symmetry and diffuseness. Pushing the normalized law by $(a')^{-1}$ gives precisely $\Pi_\theta$ evaluated at $x$ by affine invariance. This is a Borel probability kernel by integration of the nonnegative gap density, extended by any fixed ordered pair off its domain. Adjoin the rooted field $x$ to its sampled pair and call the resulting kernel $P_x$. We have proved directly that
\begin{equation}\label{eq:mixroot}
 \tau(\Phi)=\EE[w P_x(\Phi)]=\int P_x(\Phi)\,\mu(\dd x).
\end{equation}
Only nonnegative integrals and the definition of pushforward have been used.

To see why this suffices, let $E_n$ increase to the whole marked space with $\tau(E_n)<\infty$. The sets $D_n=\{x:P_x(E_n)\ge1/2\}$ cover the rooted space since $P_x$ is a probability. Equation~\eqref{eq:mixroot} gives $\mu(D_n)\le2\tau(E_n)$. Thus $\mu$ is $\sigma$-finite and \eqref{eq:mixroot} is the desired disintegration. This argument works for any probability mixture with $\sigma$-finite output.

If $Z_\theta(m^\circ)=\infty$ almost surely, $w$ takes only the values zero and infinity almost surely. The same is true of $\mu(D)$ for every $D$. A probability kernel recovering $\tau$ would force $\mu$ to be $\sigma$-finite by the preceding argument, hence zero, contradicting $\tau\ne0$. Lemma~\ref{lem:root} below exhausts the two cases.

\subsection{The Endpoint at the Root}

\begin{lemma}\label{lem:root}
Almost surely for the one-root field, simultaneously for $s\ge0$, $Z_s$ is finite if and only if $s<b$.
\end{lemma}
\begin{proof}
For $s>0$ finiteness is equivalent to $\int |x|^s\nu^\circ(\dd x)<\infty$. For an upper bound use $|x-y|^s\le C_s(|x|^s+|y|^s)$. For the reverse implication keep one variable in a bounded interval of positive mass. By \eqref{eq:outer}, the tail is comparable for each $s$ to
\[
 \sum_{j\ge0}e^{\sqrt{2\chi}\mathcal B_j-(b-s)j}Y^\infty_j .
\]
The two moment bounds and Borel--Cantelli give $|\log Y^\infty_j|=O(\log(j+2))$ almost surely. Brownian sublinear growth settles both strict cases. At equality the law of the iterated logarithm supplies infinitely many positive excursions exceeding every fixed multiple of $\log j$, so the terms do not tend to zero. These path properties work for all $s$. For $s=0$ use $Z_0=1$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:kernel}]
Since $b=W/2-\kappa/4$, $\theta<b$ is equivalent to
$(2W-3\kappa)^2<5\kappa^2-8\kappa+16$. The lower root is at most $\kappa/2<2$ since the discriminant is $4\kappa^2+(\kappa-4)^2$. At $W=\Wm$ one has $\theta=1$ and $b=1+\chi$, so $\Wm<\We$. Now use Lemma~\ref{lem:root}, \eqref{eq:unit} and \eqref{eq:dis}. For $0<\theta<b$, powers at $\theta\pm\delta$ inside $(0,b)$ dominate the logarithmic derivatives at $\theta$. This proves \eqref{eq:info}, including the conditional expectation identity for each such surface. At $\theta=0$ use the constant density one.
\end{proof}

\section{Uniform Estimates Near an Ordinary Corner}\label{sec:mixed}

From now on put the marks back at $x_1,x_2$ and use the common pinned field of \eqref{eq:phi}. The next estimates treat $\beta$ and the moment order $q$ as independent real parameters. The distinction matters when computing a moment generating function under \eqref{eq:bias}.

Fix $R=1/8$, let $I_i=\{|x-x_i|<R\}$ for $i=1,2$, and set
\[
 V_i=\int_{I_i}|x-x_i|^{-2\chi}\nu_h(\dd x),\qquad
 \mathcal O=\nu(\R\setminus(I_1\cup I_2)).
\]
Thus $V_i$ omits the smooth factor contributed by the other vertex and is independent of the parameter $\beta$. We have $L\asymp V_1+V_2+\mathcal O$ with deterministic comparison constants. In Sections~\ref{sec:mixed}--\ref{sec:bitrate} use
\[
 \beta_0=\gamma/8,\qquad |\beta|\le\beta_0,\qquad \xi=1/2.
\]
A star denotes the value at $\beta_0$. Use \eqref{eq:phi} to couple the lengths, simultaneously for all these charges, by
$\nu_\beta(\dd x)=e^{\gamma(\beta-\beta_0)l(x)/2}\nu_*(\dd x)$.
Thus $\nu_\beta\le\nu_*$ with equality on $[-1,1]$. In particular
\begin{equation}\label{eq:T}
 \sup_{|\beta|\le\beta_0}\EE \mathcal O^{r+\xi}\le\EE \mathcal O_*^{r+\xi}<\infty .
\end{equation}
Indeed $b\ge1+3\chi/4$ and $\chi(r+\xi)=1-\chi/2<\min(1,b)$. Use the regular-arc bound on the bounded part and sum \eqref{eq:outer} by subadditivity or Minkowski. Implicit constants may depend on the fixed $\gamma$.

\subsection{Positive Increments and a Meromorphic Moment}

On a copy of the pinned field define
\[
 U=\int_{|y|<1}|y|^{-2\chi}\nu_h(\dd y),\qquad
 U'=\int_{|y|<e^{-1}}|y|^{-2\chi}\nu_h(\dd y),
 \qquad C_0=U-U'.
\]
Figure~\ref{fig:shell} shows the rescaling. The positive moments of $U'$ of order below $r$ and those of $C_0$ below $r+1$ are finite by Section~\ref{sec:field}. Put
\[
 \mathcal D(z)=U^z-(U')^z,\qquad d(z)=\EE \mathcal D(z),\qquad
 \Lambda(z)=\chi z^2-az,\qquad t_j=\log(1/R)+j .
\]
Positive bases use their real logarithms. In particular $d(r)$ takes the difference before expectation.

\begin{lemma}\label{lem:incr}
There are $\delta,\eta>0$ such that
$\EE\sup_{|z-r|\le\delta}|\mathcal D(z)|^{1+\eta}<\infty$.
The function $d$ is holomorphic near $r$ and $d(r)>0$. For real $0<q<r$,
\begin{equation}\label{eq:geometric}
 \EE V_i^q=\frac{e^{\Lambda(q)t_0}d(q)}{1-e^{\Lambda(q)}}.
\end{equation}
In particular the continuation near $r$ has principal term $\cc/(r-z)$, where $\cc=d(r)/a$.
\end{lemma}
\begin{proof}
Choose $0<\delta_0<\min(r/2,1/(2(r+1)))$ and put $q_\pm=r\pm\delta_0$. Then
\[
 m_0=\max\left\{\frac{q_+}{r+1},\
            \frac1{r+1}+\frac{(q_+-1)_+}{r}\right\}<1 .
\]
In fact if $q_+>1$ the second slack is $(1/(r+1)-\delta_0)/r$. Take $\eta>0$ with $(1+\eta)m_0<1$. For $|z-r|\le\delta_0$ the fundamental theorem of calculus on positive bases gives
\[
 |\mathcal D(z)|\le |z|\int_{U'}^U (t^{q_--1}+t^{q_+-1})\dd t .
\]
For either endpoint $q$, multiply the corresponding integral by $q$ to get $U^q-(U')^q$. For $q\le1$ this is at most $C_0^q$. For $q>1$ it is bounded by a constant times $C_0^q+C_0(U')^{q-1}$. The first term has a finite $(1+\eta)$th moment by the first slack. In the second term use H\"older with reciprocal exponents strictly greater than $(1+\eta)/(r+1)$ and $(1+\eta)(q-1)/r$, respectively, summing to one. The second slack guarantees this choice. This proves the asserted bound even if $q_-<1<q_+$. The supremum is measurable by continuity and a countable dense set. The difference is entire samplewise, so the integrable bound gives holomorphy of its mean in the open disk by Fubini and Morera. Also $C_0>0$ almost surely, hence $d(r)>0$.

For $I_{ij}=\{|x-x_i|<e^{-t_j}\}$ denote the restriction of $V_i$ to $I_{ij}$ by $V_{ij}$. Set $S_{ij}=G_{i t_j}-at_j$. The exact rescaling used for \eqref{eq:shell} gives
\begin{equation}\label{eq:rescale}
 (V_{ij},V_{i,j+1})=e^{S_{ij}}(U_{ij},U'_{ij}),\qquad
 (U_{ij},U'_{ij})\ \stackrel{\rm law}{=}\ (U,U'),
\end{equation}
with the pair independent of $S_{ij}$. Indeed the rescaled field minus its semicircle average is pinned on the unit half-disk. Both lengths are measurable there by exhaustion away from $0$ and the endpoints. Their common factor is $e^{G_{it_j}-(1+\chi)t_j+2\chi t_j}$. This is exact for $V_{ij}$ because the second vertex factor was removed. These identities hold on a common event over the countably many indices. There is no independence assumption across $j$. Finiteness and the absence of a vertex atom give $V_{ij}\downarrow0$. Telescoping for real $q>0$ yields
\begin{equation}\label{eq:tel}
 V_i^q=\sum_{j\ge0} e^{q S_{ij}}\mathcal D_{ij}(q),
 \qquad \mathcal D_{ij}(q)=U_{ij}^q-(U'_{ij})^q\ge0 .
\end{equation}
For $0<q<r$ take expectations by monotone convergence and use $\EE e^{qS_{ij}}=e^{\Lambda(q)t_j}$ to obtain \eqref{eq:geometric}. On $0<\re z<r$ the moments of $U,U'$ and $V_i$ are holomorphic by domination on compact substrips by the two endpoint powers. Moreover
\[
 \re\Lambda(z)=-\chi(\re z)(r-\re z)-\chi(\operatorname{Im}z)^2<0.
\]
Consequently the identity theorem applies to \eqref{eq:geometric} on this strip. At $r$, $1-e^{\Lambda(z)}=a(r-z)+O(|z-r|^2)$ since $\Lambda'(r)=a>0$. The numerator is holomorphic there with value $d(r)$. Shrink the disk to exclude other denominator zeros. This proves the continuation with the stated sign.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[mist] (0,0) arc (180:0:2.5) -- cycle;
\fill[mint] (1.15,0) arc (180:0:1.35) -- cycle;
\fill[sand] (1.9,0) arc (180:0:.6) -- cycle;
\foreach \r in {2.5,1.35,.6}{\draw[slate] (2.5-\r,0) arc (180:0:\r);}
\draw[ink,thick] (-.35,0)--(5.35,0);
\fill[ink] (2.5,0) circle(2pt);\node[below] at (2.5,0){$x_i$};
\draw[->,tealref] (2.5,.08)--(3.81,.08);
\node at (2.62,.92){$\rho_j$};
\draw[->,ink] (5,1.2)--node[above,align=center,font=\footnotesize]{rescale\\and recenter}(7.12,1.2);
\fill[mint] (7.34,0) arc(180:0:2.02)--cycle;
\fill[sand] (8.617,0) arc(180:0:.743)--cycle;
\draw[slate] (7.34,0) arc(180:0:2.02);
\draw[slate] (8.617,0) arc(180:0:.743);
\draw[ink,thick] (7.04,0)--(11.68,0);
\fill[ink] (9.36,0) circle(2pt);
\node[below] at (9.36,0){$0$};
\node[below] at (11.38,0){$1$};
\node[below] at (7.34,0){$-1$};
\node[umber] at (9.36,.39){$U'$};
\node[tealref] at (9.36,1.25){$U-U'$};
\end{tikzpicture}
\caption{Rescaling at one ordinary insertion. After subtracting the semicircle average the rescaled field on the right has the same pinned law at every scale. The inner interval supplies $U'$ and the two outer intervals supply $U-U'$. The radii on the left are schematic.}
\label{fig:shell}
\end{figure}

\subsection{The Rest of the Field Under a Local Bias}

Choose
\begin{equation}\label{eq:s}
 s_-=1-\chi/2,\qquad s_+=1+\chi/2,\qquad v=\min(r/2,1/8).
\end{equation}
Thus $a<s_-<1<s_+<1+\chi$, $b-s_+\ge\chi/4$, and $0<v<\min(1,r)$.
Let $J_1,J_2$ be fixed nondegenerate compact intervals inside $(-1,-3/4)$ and $(3/4,1)$ respectively, and set
\[
 H=\min(\nu(J_1),\nu(J_2)),\qquad
 R_i=\int_\R\left(|x-x_i|^{s_-}+|x-x_i|^{s_+}\right)\nu(\dd x).
\]
On $I_i$ the factor omitted from $V_i$ is $|x-x_{3-i}|^{-2\chi}$. It is bounded above and below and differs from one by at most $C|x-x_i|$. Outside $I_i$ the distance from $x_i$ is at least $R$. Thus
\begin{equation}\label{eq:compare}
 |L-V_i|+V_{3-i}+\mathcal O\le C R_i .
\end{equation}

\begin{lemma}[Mixed Estimate]\label{lem:mixed}
With $\delta_0,\eta$ chosen in the proof of Lemma~\ref{lem:incr} set $u=v\eta/(1+\eta)$. Uniformly for $r-\delta_0\le q<r$, $|\beta|\le\beta_0$ and $i=1,2$,
\begin{equation}\label{eq:mixed}
 \EE\big[V_i^q(1+R_i^u+H^{-u})\big]\le\frac{C}{r-q}.
\end{equation}
The unweighted expectations of $R_i^u$ and $H^{-u}$ are also uniformly bounded.
\end{lemma}
\begin{proof}
We prove the estimate at $\beta_0$. Indeed $R_i\le R_{i,*}$, while $H$ and $V_i$ do not depend on $\beta$. For this proof write $d_i(z)=|z-x_i|$, $\rho_j=e^{-t_j}$ and
\[
 \mathcal T_{ijq}h=h+\gamma q\big[l-\log(\rho_j\vee d_i)\big].
\]
For every nonnegative Borel functional $B$ of the pinned field,
\begin{equation}\label{eq:tiltidentity}
 \EE[e^{qS_{ij}}\mathcal D_{ij}(q)B(h)]
 =e^{\Lambda(q)t_j}\EE[\mathcal D_{ij}(q) B(\mathcal T_{ijq}h)] .
\end{equation}
In fact $e^{qS_{ij}-\Lambda(q)t_j}=e^{qG_{it_j}-\chi q^2t_j}$ has mean one. The covariance of $h(z)$ with the semicircle average at $x_i$ is $2l(z)-2\log(\rho_j\vee d_i(z))$ by \eqref{eq:cov} and the circle mean of the logarithm. This calculation is understood on interior tests. Gaussian translation gives $\mathcal T_{ijq}h$ under the new law. The added function is constant on the closed half-disk of radius $\rho_j$, so the recentered field there, and hence $\mathcal D_{ij}(q)$, are unchanged. First apply the change of mean to bounded tests and then use monotone convergence. These are identities for each fixed $j,q$.

At the boundary the length multiplier is
\begin{equation}\label{eq:tilt}
 \exp\big(2\chi q[l(x)-\log(\rho_j\vee d_i(x))]\big).
\end{equation}
For finite $j$ the deterministic translation is continuous up to the boundary. The shift rule for lengths and absolute continuity justify evaluating the translated observables using this multiplier. Off $I_i$ the multiplier is bounded above and below by positive constants uniformly in $j,q$, since $(1\vee|x|)/d_i(x)$ is bounded in both directions there. Thus $H(\mathcal T_{ijq}h)$ retains every negative moment uniformly. The other vertex contributes a bounded $v$th moment to $R_{i,*}(\mathcal T_{ijq}h)$ because $v<r$. The same holds on regular compact intervals. The $k$th exterior shell contributes at most
$C\exp\{[\chi v^2-(b-s_+)v]k\}\le C e^{-\chi vk/8}$
to the sum of $v$th moments, by \eqref{eq:outer}.

On the local shell $t_k\le-\log d_i(x)\le t_k+1$ the multiplier is bounded by
\begin{equation}\label{eq:cap}
 e^{2\chi q\min(t_j,t_k+1)}
 \le e^{2a}e^{2\chi q\min(t_j,t_k)} .
\end{equation}
Here $l(x)=0$ and $0<\chi q\le a$. The extra unit in the first minimum accounts for the inner edge of the shell. By \eqref{eq:shell}, its translated contribution to $R_{i,*}$ has $v$th moment at most
\[
 C\exp\big\{[\chi v^2-av+(2\chi q-s_-)v]t_k\big\}
 \le C\exp\{-v(s_--a-\chi v)t_k\}.
\]
Now $s_--a-\chi v\ge3\chi/8$. Summing by subadditivity, and using the same calculation with the multiplier one for the unweighted bound, proves the needed $v$th moment estimates.

Put $B_i=1+R_{i,*}^u+H^{-u}$ and $b'=(1+\eta)/\eta$. Since $u b'=v$ and $(x+y+z)^{b'}\le3^{b'-1}(x^{b'}+y^{b'}+z^{b'})$ for nonnegative arguments, $\sup_{i,j,q}\EE[B_i(\mathcal T_{ijq}h)^{b'}]<\infty$. Lemma~\ref{lem:incr} gives the uniform $(1+\eta)$th moment of $\mathcal D_{ij}(q)$. H\"older bounds their product in \eqref{eq:tiltidentity} without any independence assumption. In particular each summand multiplied by $B_i$ is integrable. Multiplying the positive series \eqref{eq:tel} by $B_i$ and applying Tonelli gives, with $x=-\Lambda(q)=\chi q(r-q)\ge a(r-q)/2>0$,
\[
 \EE[V_i^qB_i]\le C\sum_{j\ge0}e^{-xt_j}
 \le\frac C{1-e^{-x}}\le C(1+1/x)\le\frac{C'}{r-q}.
\]
The penultimate inequality follows from $1+x\le e^x$, and $r-q\le\delta_0$. This proves \eqref{eq:mixed}.
\end{proof}

\section{The Perimeter Bias}\label{sec:pole}

\begin{proposition}\label{prop:pole}
For some $\delta>0$ there are holomorphic functions $B_\beta$ on $|z-r|<\delta$ bounded there uniformly for $|\beta|\le\beta_0$, such that
\begin{equation}\label{eq:pole}
 \EE L_\beta^z=\frac{2\cc}{r-z}+B_\beta(z)
 \qquad (|z-r|<\delta,\ \re z<r).
\end{equation}
For real $q\uparrow r$ in this range,
\begin{equation}\label{eq:mixture}
 \left\|\frac{L_\beta^q}{\EE L_\beta^q}\PP
   -\frac12\sum_{i=1}^2\frac{V_i^q}{\EE V_i^q}\PP\right\|_{\TV}
 =O(r-q)
\end{equation}
uniformly in $\beta$.
\end{proposition}

\begin{proof}
Write $D_\beta(z)=L_\beta^z-V_1^z-V_2^z$. We construct one integrable bound for $|D_\beta(z)|$ across \emph{both} parameters, including $\re z\ge r$. Choose $0<d<\min(1,u,\delta_0/3,r/3)$ and then $0<\delta<\min(d/2,\xi/2)$, decreasing the latter so the closed disk lies in the continuation neighborhood of Lemma~\ref{lem:incr}. Put $q=\re z$ and $q_\pm'=r\pm\delta-d$. Thus
\[
 q>d,\qquad r-\delta_0<q_-'\le q-d\le q_+'<r .
\]
Partition according to the largest of $V_1,V_2,\mathcal O_*$, resolving ties deterministically. These events do not depend on $\beta$.

On the event for $V_i$, the ratio $y=L_\beta/V_i$ is bounded above by comparability and $\mathcal O\le \mathcal O_*$. The factor of the other insertion on $I_i$ gives a uniform positive lower bound. On a fixed compact positive interval containing this range and $1$, the derivative $z y^{z-1}$ is uniformly bounded for $|z-r|\le\delta$. Hence $|y^z-1|\le C|y-1|^d$. Put $j=3-i$. By \eqref{eq:compare} and $V_j\le V_i$,
\begin{align*}
 |L_\beta^z-V_i^z|&\le C V_i^{q-d}|L_\beta-V_i|^d
                      \le C V_i^{q-d}R_{i,*}^d,\\
 |V_j^z|&=V_j^{q-d} V_j^d\le C V_i^{q-d}R_{i,*}^d .
\end{align*}
On the event for $\mathcal O_*$, all three bases are at most $C \mathcal O_*$. Thus a common bound on all events is
\begin{equation}\label{eq:envelope}
 |D_\beta(z)|\le C\left(1+\mathcal O_*^{r+\xi}+
 \sum_{i=1}^2 (V_i^{q_-'}+V_i^{q_+'})(1+R_{i,*}^{u})\right).
\end{equation}
Here the sum of the two endpoint powers covers $V_i$ below and above one. The right side is integrable by \eqref{eq:T} and \eqref{eq:mixed} at the two fixed exponents with charge $\beta_0$.

For each $\beta$ the sample difference is entire. The bound gives continuity under expectation and permits Fubini on every triangular contour in the disk. Morera's theorem gives holomorphy of $\EE D_\beta(z)$ there. Only for $q<r$ do we separate the three expectations. Let $B_V(z)$ be the holomorphic part of $\EE V_1^z$ after removing $\cc/(r-z)$. Both vertices have the same law. Consequently
\[
 B_\beta(z)=2B_V(z)+\EE D_\beta(z).
\]
The bound \eqref{eq:envelope} and compactness of the closed disk for $B_V$ prove the claimed uniform bound.

For real $q<r$ close to $r$ put $f=L_\beta^q$, $g=V_1^q+V_2^q$, $A_f=\EE f$, $A_g=\EE g$. Both masses are positive and finite. The triangle inequality yields
\[
 \EE\left|\frac f{A_f}-\frac g{A_g}\right|
 \le\frac{\EE|f-g|+|A_f-A_g|}{A_f}
 \le\frac{2\EE|f-g|}{A_f}.
\]
The numerator is bounded by \eqref{eq:envelope} and $A_f\sim 2\cc/(r-q)$ uniformly. Since $A_g=2\EE V_i^q$, the second density is the equal mixture in \eqref{eq:mixture}. Total variation is half the displayed $L^1$ distance.
\end{proof}

\begin{corollary}\label{cor:logL}
Under \eqref{eq:bias},
\begin{equation}\label{eq:mgf}
 \Ee e^{t\eps\log L}=\frac1{1-t}+O_t(\eps)\quad(t<1),\qquad
 \Ee\log L=\eps^{-1}+O(1).
\end{equation}
Consequently $\eps\log L\Longrightarrow E$ with convergence of all positive absolute moments.
\end{corollary}
\begin{proof}
Fix $t<1$ and take $\eps$ sufficiently small depending on $t$ that both exponents below lie in the left half of the disk in \eqref{eq:pole}. Set $c=2\cc>0$, $p=r-\eps$ and $\beta=\gamma\eps$. At this \emph{same} charge in both expectations,
\[
 \Ee e^{t\eps\log L}
  =\frac{\EE L_\beta^{r-(1-t)\eps}}{\EE L_\beta^{r-\eps}}
  =\frac{c/(1-t)+\eps B_\beta(r-(1-t)\eps)}
         {c+\eps B_\beta(p)}.
\]
The denominator is at least $c/2$ for small $\eps$. This gives the first estimate.

For the mean, differentiate in the order $z$ at $p$ with $\beta$ held fixed. For each $\eps$ choose $0<\alpha<\min(p,\eps)$. The neighboring powers $L_\beta^{p\pm\alpha}$ have finite expectations and their sum, times a constant depending on $\alpha$, dominates $L_\beta^q|\log L_\beta|$ for $|q-p|\le\alpha/2$. The logarithmic derivative therefore equals $\Ee\log L$. By Cauchy's estimate on the circle of radius $\delta/2$ about $p$, for $\eps<\delta/4$ we have $|B'_\beta(p)|\le 2M/\delta$ where $M$ is a common bound on the disk. Hence
\begin{equation}\label{eq:meanpole}
 \Ee\log L-\frac1\eps
 =\frac{c/\eps^2+B'_\beta(p)}{c/\eps+B_\beta(p)}-\frac1\eps
 =\frac{\eps B'_\beta(p)-B_\beta(p)}{c+\eps B_\beta(p)}=O(1).
\end{equation}
Convergence of moment generating functions near zero gives the distributional limit. Taking $t=\pm1/2$ bounds the exponential moment of $|\eps\log L|/2$ uniformly, giving convergence of all positive absolute moments.
\end{proof}

\section{From the Auxiliary Length to Information}\label{sec:intrinsic}

We now work in \eqref{eq:phi}, so $m=\nu/L$ and the actual gap $x_2-x_1$ equals one. In a different chart $\log L$ from this construction is unavailable. What transfers to the surface is its comparison with three intrinsic quantities.

\begin{lemma}\label{lem:transfer}
On the interval fixed in \eqref{eq:s}, put
\[
 F(s)=\log(L Z_s),\qquad M=\sup_{s_-\le s\le s_+}|F(s)|.
\]
There exist $c_0,\eps_0>0$ and $0<d_0<1$ such that
\begin{equation}\label{eq:transfer}
 \sup_{0<\eps<\eps_0}\Ee e^{c_0(M+|\log(L\pmin)|)}<\infty,
 \qquad \Ee\pmin^{d_0}=O(\eps).
\end{equation}
\end{lemma}
\begin{proof}
There are constants $c,C>0$ independent of $s$ in this interval such that, for either $i$,
\begin{equation}\label{eq:sand}
 cH\le LZ_s\le CR_i,\qquad H\le L\pmin\le CR_i.
\end{equation}
For each $x$, at least one of $J_1,J_2$ is separated from $x$ by half their mutual distance. Integrate $|x-y|^s$ first in $\nu(\dd y)$, then in $m(\dd x)$. The upper bound follows by centering both variables at $x_i$ and using the two powers in $R_i$. Each adjacent arc contains one of the intervals $J_j$. For the upper bound on the minimum use the rightmost arc if $i=1$ and the leftmost if $i=2$. These are at distance at least one from the corresponding $x_i$.

For sufficiently small $c_0$ the exponential in \eqref{eq:transfer} is at most $C(1+R_i^u+H^{-u})$ for either $i$, by \eqref{eq:sand}. Under the original law bound $L^p$ by $C(V_1^p+V_2^p+\mathcal O^p)$, taking $\eps$ small enough that $p>0$. For the $V_i$ terms use \eqref{eq:mixed} at $q=p$. For $\mathcal O$ use H\"older with exponent $(r+\xi)/r>1$ on $\mathcal O^p$, \eqref{eq:T} and the unweighted small moments in Lemma~\ref{lem:mixed}. Decrease $c_0$ to accommodate the conjugate exponent. Dividing by $\EE L^p\asymp1/\eps$ proves the first bound.

For the second take $d_0$ small enough that $p-d_0\ge r-\delta_0$ and $d_0\le u$, and also $d_0(r+\xi)/\xi\le u$. Then
\[
 \Ee\pmin^{d_0}
 =\frac{\EE[L^{p-d_0}(L\pmin)^{d_0}]}{\EE L^p}.
\]
The same decomposition now bounds the numerator by $C(1+1/(\eps+d_0))$, using \eqref{eq:sand} with the appropriate $i$. This is bounded for fixed $d_0>0$.
\end{proof}

\begin{proof}[Leading Estimates for Theorem~\ref{thm:main}]
For small $\eps$ the number $\theta=1-(1+\chi)\eps+\chi\eps^2$ stays a fixed distance from both ends of $[s_-,s_+]$. The function $F$ is convex by H\"older. The two secant slopes therefore bound $|F'(\theta)|$ by a constant times $M$. From \eqref{eq:info} in the marked chart,
\begin{align*}
 \I-\log L&=-F(\theta),\\
 K-\log L&=\theta F'(\theta)-F(\theta),\\
 D-\log L&=-\log(L\pmin).
\end{align*}
Lemma~\ref{lem:transfer} gives a uniform exponential moment for the sum of the absolute errors at a sufficiently small positive rate. This proves \eqref{eq:exp}. The errors vanish after multiplication by $\eps$, jointly in every finite $L^q$ with $q\ge1$. Corollary~\ref{cor:logL} proves the joint limit and the mean estimates up to $O(1)$. Uniform exponential bounds at the scaled level give uniform integrability of each product of positive powers. Finally $\I$ is integrable here, so $\Ee K=\Ee\I$ by conditioning.
\end{proof}

One can interpret the mean literally as a relative entropy on marked surfaces. Start with the same erased law and reinsert the marks using $\Pi_0$. The likelihood ratio of the original marked law against this new law is $e^{\I}$ by disintegration. Its relative entropy is $\Ee K$. This interpretation does not depend on the chart used in the proof.

The finite part of the mean and the limit of $\Ee(D-K)$ are derived in Section~\ref{sec:residual}. Only the estimates just proved will be used before then.

\section{The Rate of Approach to One Bit}\label{sec:bitrate}
When a random quantity converges very fast on most samples, its mean may still depend on a small set of exceptional surfaces. We identify that contribution by integrating against the infinite measure at the endpoint.

\subsection{Testing Which Point Is Near the Corner}
For a probability $m$ on the line let $\mathcal M_s(m)$ denote the mutual information for the randomly labelled pair with gap power $s$. If $B_0$ is a Borel set, put
\[
 e_0=P_s\{ \one_{B_0}(X_1)=\one_{B_0}(X_2)\}.
\]
Figure~\ref{fig:binary} illustrates the test. The next estimate uses a test on a \emph{fixed} measure. We will choose the test using the actual triangle marks. With this choice kept fixed, the test probabilities refer to a fresh pair sampled under $P_s$. The inequality holds for every set and its left side is invariant under affine chart changes.

\begin{lemma}[A Binary Test]\label{lem:binary}
For $0<s\le1$ with $0<Z_s<\infty$ and $0<\tau<1$,
\begin{equation}\label{eq:binary}
 0\le\log 2-\mathcal M_s(m)
 \le e_0\log 2+h_2(e_0)\le C_\tau e_0^\tau.
\end{equation}
\end{lemma}
\begin{proof}
In this proof $H(\cdot)$ denotes Shannon entropy. Set $U_j=\one_{B_0}(X_j)$ and $F_0=\one_{\{U_1=U_2\}}$. On $\{F_0=0\}$ the first bit is fair by exchangeability. Thus
$H(U_1)\ge H(U_1\mid F_0)\ge(1-e_0)\log2$.
Knowing $U_2$ and $F_0$ determines $U_1$, so
$H(U_1\mid U_2)\le H(F_0)=h_2(e_0)$.
Data processing gives $\mathcal M_s(m)\ge H(U_1)-H(U_1\mid U_2)$, and Theorem~\ref{thm:metric} supplies the other direction. We will also use the sharper elementary bound
\[
 e_0\log 2+h_2(e_0)\le e_0\log(2e/e_0)\le C_\tau e_0^\tau .
\]
Indeed $-(1-x)\log(1-x)\le x$, and $x^{1-\tau}\log(1/x)$ is bounded for $0<x\le1$. Take the continuous value at zero.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\p/\q in {0/0/0/1,1/0/1/2,0/1/1/2,1/1/0/1}{
\ifnum\p=1\relax\fill[mint] (\a,\b) rectangle ++(1,1);\fi
\draw[slate] (\a,\b) rectangle ++(1,1);
\ifnum\p=1\relax\node[tealref] at (\a+.5,\b+.5) {$1/2$};\else\node at (\a+.5,\b+.5) {$0$};\fi}
\node at (1,-.47) {two-point law};
\node at (.5,2.26) {$0$};\node at (1.5,2.26) {$1$};
\node at (-.28,1.5) {$1$};\node at (-.28,.5) {$0$};
\begin{scope}[shift={(4.6,0)}]
\fill[sand] (0,0) rectangle (1,1);\fill[sand] (1,1) rectangle (2,2);
\fill[mint] (0,1) rectangle (1,2);\fill[mint] (1,0) rectangle (2,1);
\draw[slate] (0,0) grid (2,2);
\node[umber] at (.5,.5){$e_{00}$};\node[umber] at (1.5,1.5){$e_{11}$};
\node[tealref] at (1.5,.5){$q$};\node[tealref] at (.5,1.5){$q$};
\node at (.5,2.26) {$0$};\node at (1.5,2.26) {$1$};
\node at (-.28,1.5) {$1$};\node at (-.28,.5) {$0$};
\node at (1,-.47){binary test};
\end{scope}
\draw[->,thick,ink] (4.03,1)--node[above]{$e_0\to0$}(2.4,1);
\node[right,text width=4.9cm] at (7.11,1){$e_0=e_{00}+e_{11}$\\[4pt]$2q=1-e_0$\\[6pt]With high probability exactly one point is in the selected region.};
\end{tikzpicture}
\caption{The two membership bits of a randomly labelled pair. The row and column record membership of the first and second points. At zero error the binary law carries one bit. The limit is a statement about this test and requires no weak limit on a common two-point space.}
\label{fig:binary}
\end{figure}

Work in the pinned chart of \eqref{eq:phi} and use $H,R_i,s_\pm$ from Section~\ref{sec:mixed}. Choose
\[
 s_*=(1+s_-)/2,\qquad 1/s_*<w<1/s_-,\qquad
 \sigma=\min\{ws_*-1,1-ws_-\}>0 .
\]
For instance $w=2/(s_*+s_-)$ makes both exponents equal to $(s_*-s_-)/(s_*+s_-)$. All constants in what follows may depend on $\gamma$.

\begin{lemma}[Two Regions]\label{lem:regions}
For $L\ge1$, $s_*\le s\le1$ and either $i$, use $B_0=\{x:|x-x_i|\le L^{-w}\}$. Then
\begin{equation}\label{eq:regions}
 e_0\le C L^{-\sigma}(1+R_i^2)H^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
Write $d_i(x)=|x-x_i|$. By \eqref{eq:sand}, $Z_s\ge cH/L$. Two points inside $B_0$ have distance at most $2L^{-w}$. The probability of this event under $P_s$ is therefore at most $C L^{1-ws_*}/H$. On the other hand
\[
 m(B_0^c)\le L^{ws_-}m(d_i^{s_-})\le L^{ws_- -1}R_i .
\]
Since $|x-y|^s\le d_i(x)^s+d_i(y)^s$,
\[
 P_s(B_0^c\times B_0^c)
 \le\frac{2m(d_i^s)m(B_0^c)}{Z_s}
 \le C L^{ws_- -1}R_i^2/H .
\]
Adding proves the estimate.
\end{proof}

\subsection{Integration at the Endpoint}
For a pinned sample $h$ write $m_\beta=\nu_{\phi_\beta}/L_\beta$ and
\[
 \mathcal D_\beta^{\rm bit}=\log2-\mathcal M_{\theta}(m_\beta),
 \qquad \theta=1-\Delta_\beta .
\]
At $\beta=0$ this expression uses $s=1$ and the unweighted pinned field. We restrict here to $\beta\ge0$ small enough that $\theta\ge s_*$.

\begin{proposition}[Integrability of the Limiting Deficit]\label{prop:bitdom}
On the common probability space of Section~\ref{sec:mixed},
\[
 L_\beta^{r-\beta/\gamma}\mathcal D_\beta^{\rm bit}
 \longrightarrow L_0^r\mathcal D_0^{\rm bit}
 \quad\text{almost surely and in }L^1(\PP)\quad(\beta\downarrow0).
\]
Its expectation at the endpoint is strictly positive and finite.
\end{proposition}
\begin{proof}
We work on one event of $\PP$-probability one at fixed $\gamma$. Use the density in Section~\ref{sec:mixed} relative to $\nu_*$ for every $\beta$. The endpoint masses are finite and positive. By the unweighted assertion of Lemma~\ref{lem:mixed} at $\beta_0$, $R_{i,*}<\infty$ almost surely, so that $\int (1+|x|^{s_+})\nu_*(\dd x)<\infty$. Only a pathwise bound is needed here. Write $g_\beta=\dmu m_\beta/\dmu\nu_*$. For $0\le\beta\le\beta_0$, $L_\beta\ge L_0$ and $0\le g_\beta\le L_0^{-1}$. As $\beta\downarrow0$, first $L_\beta\to L_0$ by dominated convergence, then $g_\beta\to g_0$ pointwise.

For $s_*\le s\le1$ put $k_s(x,y)=|x-y|^s$ and $D_{\beta,s}(x)=\int k_s(x,y)m_\beta(\dd y)$. With $0\log0=0$,
\[
 k_s+|k_s\log k_s|\le C(1+|x|^{s_+}+|y|^{s_+}).
\]
Also $D_{\beta,s}(x)\le C(h)(1+|x|)$, so $|D_{\beta,s}\log D_{\beta,s}|\le C'(h)(1+|x|^{s_+})$. Dominated convergence in $y$ gives pointwise convergence of the degrees as $(\beta,s)\to(0,1)$ in this range. Computing $Z_s$ for $m_\beta$ gives
\[
 \mathcal M_s(m_\beta)=\log Z_s+
 \frac{1}{Z_s}\left(
 \iint k_s\log k_s\,\dd m_\beta^{\otimes2}
 -2\int D_{\beta,s}\log D_{\beta,s}\,\dd m_\beta\right).
\]
This is the expansion of the joint log density against the product of the marginals. Apply the bounds to the densities against $\nu_*^{\otimes2}$ and $\nu_*$. The limiting $Z_1$ is positive by diffuseness. Taking $s=\theta$ proves almost sure convergence, including the varying power of $L_\beta$.

We give the integrable majorant in a form that also controls small powers of the deficit. Choose $0<\tau<1$ with $3\tau\le u$ and $0<\zeta:=\sigma\tau<\delta_0$. Take $\eps>0$ small enough that $\beta\le\beta_0$, $\theta\ge s_*$ and $p=r-\eps>0$. All estimates below include $\eps=0$. On $L\ge1$, Lemmas~\ref{lem:binary} and~\ref{lem:regions} give, for either $i$,
\[
 \mathcal D_\beta^{\rm bit}\le C L^{-\zeta} B_i,
 \qquad B_i=1+R_{i,*}^u+H^{-u}.
\]
Indeed the product $(1+R_i^2)^\tau H^{-\tau}$ is at most $2^\tau\max(1,R_{i,*},H^{-1})^{3\tau}\le 2^\tau B_i$.

For $0<t\le1$ use $p\le r$, $B_i^t\le B_i$ and $0<r-\zeta t<r$. On $L\ge1$ when $V_i$ is largest among $V_1,V_2,\mathcal O_*$, we have $L\le C_0 V_i$ with $C_0\ge1$. Hence $L^p(\mathcal D_\beta^{\rm bit})^t\le C L^{r-\zeta t} B_i\le C'V_i^{r-\zeta t} B_i$, uniformly in $t$. When $\mathcal O_*$ is largest use $L\le C_0\mathcal O_*$ and $0\le\mathcal D_\beta^{\rm bit}\le\log2<1$. For $L<1$ the integrand is at most one. Consequently
\begin{equation}\label{eq:dompower}
 \begin{aligned}
 0\le L_\beta^p(\mathcal D_\beta^{\rm bit})^t
 &\le A_t:=C\left(1+\mathcal O_*^r+\sum_{i=1}^2 V_i^{r-\zeta t} B_i\right),\\
 \EE A_t&\le C'/t,\qquad 0<t\le1 .
 \end{aligned}
\end{equation}
The expectation bound follows from \eqref{eq:T} and \eqref{eq:mixed} at the order $r-\zeta t$, independent of $\beta$. For $t=1$, dominated convergence proves the asserted $L^1$ limit. The endpoint boundary probability is diffuse and has finite first moment. The strict case of Theorem~\ref{thm:metric} gives positivity.
\end{proof}

\begin{proof}[Proof of the Rate in Theorem~\ref{thm:oneintro}]
By \eqref{eq:bias} the expectation of the deficit under $\Pe$ is the expectation in Proposition~\ref{prop:bitdom} divided by $\EE L_\beta^p\sim 2\cc/\eps$ from Proposition~\ref{prop:pole}. This gives
\begin{equation}\label{eq:bitconstant}
 c_\gamma^{\rm bit}=
 \frac{\EE[L_0^r(\log2-\mathcal M_1(m_0))]}{2\cc}
 \ \in(0,\infty).
\end{equation}
In particular the numerator integrates a nonnegative functional against the infinite endpoint measure. The denominator is the residue coefficient in the convention $1/(r-z)$.

For the probability assertion, \eqref{eq:dompower} and the same pole give $\Ee[(\log2-\mathcal M)^t]\le C\eps/t$ for $0<t\le1$, with a constant independent of $t,\eps$. Given $0<y<1$, take $t=(1+\log(1/y))^{-1}$. Then $y^{-t}\le e$, so Markov's inequality gives
\begin{equation}\label{eq:smalltail}
 \Pe\{\log2-\mathcal M>y\}\le C_\gamma'\eps(1+\log(1/y)).
\end{equation}
Taking $y=b'\eps^N$ for any fixed $b',N>0$ proves \eqref{eq:rate}. In particular for each $0<q<1$ one can choose $c_q>0$ so that the $q$-quantile is at most $\exp(-c_q/\eps)$ for small $\eps$. Indeed choose $C_\gamma' c_q<1-q$.
\end{proof}

For any fixed event $G$ of the pinned field the same dominated convergence argument gives
\[
 \lim_{\eps\downarrow0}\eps^{-1}\Ee[\one_G\mathcal D_\beta^{\rm bit}]
 =\frac{\EE[\one_G L_0^r\mathcal D_0^{\rm bit}]}{2\cc}.
\]
For instance take $G=\{L_{\beta_0}\le M_0\}$. For all sufficiently large fixed $M_0$ its probability is of order $\eps$ under $\Pe$, by bounded convergence in the numerator of \eqref{eq:bias}. As $M_0$ increases, its contribution to the coefficient increases to the full value in \eqref{eq:bitconstant}. 

This conclusion can be formulated using events that one can recognize from the erased surface. Indeed the last choice of $G$ used a chart fixed by the original marks.

\begin{corollary}[Exceptional Surfaces]\label{cor:rare}
Let $\mathfrak N_\gamma$ be the image of $(2\cc)^{-1} L_0^r\PP$ by the endpoint deficit $\mathcal D_0^{\rm bit}$. It is a locally finite measure on $(0,\log2]$. For each $t\in(0,\log2)$ with $\mathfrak N_\gamma(\{t\})=0$,
\begin{equation}\label{eq:rare}
 \lim_{\eps\downarrow0}\frac{\Pe(\log2-\mathcal M>t)}{\eps}
 =\mathfrak N_\gamma((t,\log2]).
\end{equation}
The right hand side is positive for all sufficiently small $t>0$. Moreover
\[
 \lim_{\eps\downarrow0}\frac{\Var_{\eps}(\mathcal M)}{\eps}
 =\int v^2\,\mathfrak N_\gamma(\dd v)\in(0,\infty).
\]
\end{corollary}
\begin{proof}
The first moment of $\mathfrak N_\gamma$ is $c_\gamma^{\rm bit}\in(0,\infty)$. This gives local finiteness and positivity of the tails for small $t$. Put $v_\beta=\mathcal D_\beta^{\rm bit}$. The indicators of $v_\beta>t$ converge almost surely at the stated thresholds, since the endpoint weight is positive. Both $\one_{\{v_\beta>t\}}$ and $v_\beta^2$ are bounded by $(t^{-1}+\log2)v_\beta$. Multiply by $L_\beta^p$ and use the integrable envelope of Proposition~\ref{prop:bitdom}. Divide by $\eps\EE L_\beta^p\to 2\cc$. The square of the mean deficit is $O(\eps^2)$ and does not contribute to the variance limit.
\end{proof}

In particular the mean contribution from $\log2-\mathcal M>t$, divided by $\eps$, tends to $\int_{(t,\log2]}v\,\mathfrak N_\gamma(\dd v)$ by the same proof. Letting $t$ decrease to zero through continuity points recovers the full coefficient. This explains why the first-order loss can be hard to see in typical samples.

\section{Information in the Erased Surface}\label{sec:prediction}
\subsection{The Best Predictor Without the Surface}
Use the standard Borel slice constructed in Section~\ref{ssec:quotient}. For each surface, the conditional map
$(u,v)\mapsto (F_m(u),1-F_m(v))$ is a bijection from $u<v$ to the open spacing simplex, since $F_m(t)=m((-\infty,t))$ is continuous and strictly increasing onto $(0,1)$. Its inverse is jointly measurable by rational approximation to quantiles. Under the reference $\Pi_0$, the probability integral transform gives the density $2$ on this simplex. Thus, if $\mathsf P$ is the joint experiment of Theorem~\ref{thm:prediction}, then
\begin{equation}\label{eq:chain}
 \Ee K=\KL(\mathsf P_{\X,T}\Vert\mathsf P_\X\otimes\zref)
 =\MI(\X;T)+\KL(\mathsf P_T\Vert\zref).
\end{equation}
Indeed the conditional log likelihood in these coordinates is exactly $\I$. More generally, replacing $\zref$ by any predictor $Q'$ independent of the surface on the right replaces the last term by $\KL(\mathsf P_T\Vert Q')$. This is the relative-entropy chain rule, obtained by factoring the density through the actual marginal of $T$ when the cost is finite. Hence the minimum over predictors equals $\MI(\X;T)$ and is attained at $\mathsf P_T$.

There is a simple near optimizer. Tilt $\zref$ by the density $\pmin^{\eps-1}/N_\eps$ and call the resulting law $Q_\eps$. In this formula $\pmin$ denotes the smaller of the two coordinates on the simplex. Its normalizer is
\begin{equation}\label{eq:normalizer}
 N_\eps=4\int_0^{1/2}x^{\eps-1}(1-2x)\dd x
        =\frac{4\cdot2^{-\eps}}{\eps(1+\eps)} .
\end{equation}
For a fixed value $x$ and a choice of the smaller coordinate, the other ranges from $x$ to $1-x$. Figure~\ref{fig:predictor} gives a direct sampler. The mean error bounds in Section~\ref{sec:intrinsic} give
\begin{align}
 \MI(\X;T)&\le\KL(\mathsf P_{\X,T}\Vert\mathsf P_\X\otimes Q_\eps)\notag\\
 &=\Ee K-(1-\eps)\Ee D+\log N_\eps
   =\log(1/\eps)+O(1).\label{eq:predictor}
\end{align}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=3.8cm,y=3.8cm,font=\small]
\fill[mist] (0,0)--(1,0)--(0,1)--cycle;
\fill[sand] (0,0)--(.14,.14)--(.14,.86)--(0,1)--cycle;
\fill[mint] (0,0)--(.14,.14)--(.86,.14)--(1,0)--cycle;
\draw[slate,->] (0,0)--(1.08,0) node[right]{$A$};
\draw[slate,->] (0,0)--(0,1.08) node[above]{$C$};
\draw[slate] (1,0)--(0,1);
\draw[slate,densely dashed] (0,0)--(.5,.5);
\draw[umber,very thick] (.14,.14)--(.14,.86);
\draw[tealref,very thick,dashed] (.14,.14)--(.86,.14);
\node[below] at (.14,0){$x$}; \node[left] at (0,.14){$x$};
\node[below] at (1,0){$1$};\node[left] at (0,1){$1$};
\node[right,align=left,ink,text width=6.3cm] at (1.32,.51){
Choose the smaller share $x$ with density\\[3pt]
$\displaystyle 4x^{\eps-1}(1-2x)/N_\eps.$\\[8pt]
Flip a fair coin to select a segment.\\[4pt]
Draw the other share uniformly on\\[2pt]
$[x,1-x]$ and fill in $B=1-A-C$.};
\end{tikzpicture}
\caption{Sampling under $Q_\eps$. For a given value of $\pmin$, the two segments inside the spacing simplex have identical lengths. The cost in \eqref{eq:predictor} exceeds the best possible cost by a bounded amount.}
\label{fig:predictor}
\end{figure}

\subsection{Why Rounding Keeps the Leading Information}
Weak convergence of $\eps\log L$ alone would allow the mass to concentrate on a sparse lattice whose mesh in the unscaled variable increases. We need control at a \emph{fixed} scale.

\begin{lemma}[A Unit-Interval Estimate]\label{lem:smallball}
Uniformly in $y\in\R$ we have $\Pe\{|\log L-y|\le1\}\le C\eps$ for all sufficiently small $\eps$.
\end{lemma}
\begin{proof}
Take $b_0\in(0,1)$ so small that the arguments $p+it$ with $|t|\le2b_0$ remain in the disk of Proposition~\ref{prop:pole}. With $c=2\cc$,
\[
 \Ee e^{it\log L}
 =\frac{c/(\eps-it)+B_\beta(p+it)}{c/\eps+B_\beta(p)}
 =\frac{\eps}{\eps-it}+O(\eps).
\]
The error is uniform since $|\eps/(\eps-it)|\le1$. The integrable function
$g(x)=(\sin(b_0x)/(b_0x))^2$, with $g(0)=1$, is the characteristic function of the difference of two independent uniform variables on $[-b_0,b_0]$. Multiply the preceding estimate by $e^{-ity}$ and integrate over that difference law. The leading characteristic function is that of an exponential of rate $\eps$, with density at most $\eps$. Fubini gives $\Ee g(\log L-y)\le\eps\|g\|_1+C\eps$. Now use $\inf_{[-1,1]}g>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prediction}]
Put $N=\lfloor\log L\rfloor$, $U_0=\lfloor K\rfloor$, $V_0=\lfloor D\rfloor$. For any integer-valued $R'$ of finite first absolute moment, comparison with the mass function proportional to $e^{-|j|}$ gives
$H(R')\le\log\sum_{j\in\mathbb Z}e^{-|j|}+\EE|R'|$. All entropies below are therefore finite. By Lemma~\ref{lem:smallball}, every atom of $N$ has probability at most $C\eps$, whence $H(N)\ge\log(1/\eps)-O(1)$. The bounded mean errors from Section~\ref{sec:intrinsic} give
\[
 H(N\mid U_0)\le H(N-U_0)=O(1),\qquad H(N\mid V_0)=O(1).
\]
By the chain rule, $\MI(U_0;V_0)\ge\MI(N;V_0)-H(N\mid U_0)$. Data processing and \eqref{eq:predictor} now give
\[
 \log(1/\eps)-O(1)\le\MI(U_0;V_0)
 \le\MI(K;D)\le\MI(\X;T)\le\log(1/\eps)+O(1).
\]
Subtract in \eqref{eq:chain} to get the marginal cost in \eqref{eq:pointwise}. Subtracting instead in \eqref{eq:predictor} gives $\KL(\mathsf P_T\Vert Q_\eps)=O(1)$. The negative part of the log density under $\mathsf P_T$ has expectation at most $1/e$ since $-x\log x\le1/e$ on $[0,1]$. Thus the absolute first moment of that log density is bounded. Finally
\[
 \imath=\I-(1-\eps)D+\log N_\eps
       -\log\frac{\dmu\mathsf P_T}{\dmu Q_\eps}(T).
\]
Use \eqref{eq:exp}, $\eps\Ee D=O(1)$ and \eqref{eq:normalizer} to conclude.
\end{proof}

\section{The Limiting Split of the Boundary}\label{sec:split}
\subsection{Cuts and Shifted Grids}
At exponent one the gap is an integral over the position of a cut. The next elementary description motivates the fractional-power argument.

\begin{lemma}[Conditional Cut]\label{lem:cut}
For a fixed diffuse full-support $m$ with $Z_1<\infty$, let $F_m(t)=m((-\infty,t))$. Under $\Pi_1$, first choose $t$ with density
$2F_m(t)(1-F_m(t))/Z_1$ relative to Lebesgue measure. Given $z=F_m(t)$, the two adjacent shares have law
\begin{equation}\label{eq:uniforms}
 (A,C)=(zU_1,(1-z)U_2)
\end{equation}
for independent uniform variables $U_1,U_2$ on $[0,1]$.
\end{lemma}
\begin{proof}
Insert $v-u=\int\one_{\{u<t<v\}}\dd t$ in \eqref{eq:kernel} and use Tonelli. Given $t$, the two points have independent normalized restrictions of $m$ to the corresponding half-lines. The probability integral transform proves \eqref{eq:uniforms}.
\end{proof}

For the actual exponent we can work directly with intervals. This gives estimates for both relative entropy and total variation. Write $Z=\pmax$ again, reserving $Z_s$ for the gap moment.

\begin{proposition}[A Bound Uniform in the Boundary Measure]\label{prop:grid}
Let $m$ be a diffuse full-support probability on $\R$, $0<s<1$ and $Z_s<\infty$. Under the ordered-pair law $\Pi_s$ set $X_0=(\pmin,J)$. Write $P$ for the induced law of $X_0,Z$. For every $0<d<1$,
\begin{align}
 \KL(P\Vert P_{X_0}\otimes\U)&\le C_d\,\EE_P\pmin^d,\qquad
 C_d=2\cdot8^d(12+4/[e(1-d)]),\label{eq:gridkl}\\
 \|P-P_{X_0}\otimes\U\|_{\TV}&\le192\,\EE_P\pmin.\label{eq:gridtv}
\end{align}
\end{proposition}
\begin{proof}
For $t\ge0$ splitting the integral at $h=t$ gives
\[
 t^s=s(1-s)\int_0^\infty h^{s-1}\min(1,t/h)\dd h .
\]
For a grid of width $h$ with shift uniform on $[0,h)$, the minimum is the probability that points distance $t$ apart occupy different cells. Thus by Tonelli, $\Pi_s$ is a mixture of sorted independent samples conditioned to occupy different cells. The mixing measure on grids multiplies $s(1-s)h^{s-1}\dd h$ times the uniform shift law by the probability of separation and divides by $Z_s$. It is a probability although the initial scale measure is infinite. The reference $P_{X_0}\otimes\U$ mixes with the very same weights. By joint convexity of relative entropy and total variation, it suffices to prove both inequalities for each fixed grid.

In quantile coordinates the cells partition $(0,1)$ into intervals of lengths $w_j$. Let $\delta=1-\max_j w_j$ and $q=1-\sum_jw_j^2$, the separation probability. A positive maximum exists by summability, and $\delta\le q\le2\delta$. Before conditioning, the probability that $\pmin\le t$ is $1-(1-2t)^2\le4t$ for $0\le t\le1/2$. In particular at $t=q/8$, dividing by $q$ gives
\begin{equation}\label{eq:sep}
 \EE_{\rm sep}\pmin^d\ge\tfrac12(\delta/8)^d,\qquad 0<d\le1.
\end{equation}

In the branch where $A$ is shorter and equals $x\in(0,1/2)$, let $b(x)$ be the right endpoint of the cell containing $x$. The second quantile must be between $b(x)$ and $1-x$, so the larger share is uniform on $[x,1-b(x)]$ when $\ell(x)=(1-b(x)-x)_+>0$. The density of $x$ on this branch is $2\ell(x)/q$. Figure~\ref{fig:grid} illustrates the constraint. For the branch where $C$ is shorter, reflect the partition and use the same argument. Conditional on each $x$ and label, a uniform law on an interval of length $\ell$ has relative entropy $-\log\ell$ and total variation $1-\ell$ against $\U$. Consequently the discrepancies equal
\begin{equation}\label{eq:gridint}
 \frac2q\sum_{\rm branches}\int_0^{1/2}g(\ell(x))\dd x,\qquad
 g(t)=-t\log t\quad\text{or}\quad g(t)=t(1-t),
\end{equation}
respectively. The branch label is retained in this equality. It follows directly by integrating the densities, with zero contribution when $\ell=0$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=10.8cm,y=1cm,font=\small]
\fill[mist] (0,0) rectangle (.23,.55);
\fill[mint] (.23,0) rectangle (.68,.55);
\fill[sand] (.68,0) rectangle (.88,.55);
\draw[slate] (0,0) rectangle (1,.55);
\foreach \x in {.23,.68,.88}{\draw[slate] (\x,0)--(\x,.55);}
\draw[tealref,very thick] (.1,-.12)--(.1,.68);
\draw[umber,very thick,dashed] (.9,-.12)--(.9,.68);
\draw[<->,ink] (.23,.89)--node[above]{$\ell(x)=1-x-b(x)$}(.9,.89);
\draw[slate,dotted] (.23,.55)--(.23,.93);
\draw[slate,dotted] (.9,.55)--(.9,.93);
\node[below] at (0,0){$0$};\node[below] at (.1,-.07){$x$};
\node[below] at (.23,0){$b(x)$};\node[below] at (.9,-.07){$1-x$};\node[below] at (1,0){$1$};
\end{tikzpicture}
\caption{A grid in length quantiles. If $A=x$ is the smaller share, separation rules out the remainder of its cell. The other quantile must lie in the indicated interval. Its distance to $1$ is the larger share.}
\label{fig:grid}
\end{figure}

If $\delta\ge1/4$, \eqref{eq:gridint} is at most $8/e$ for relative entropy, and total variation is at most one. For $\delta<1/4$ the largest cell $[\alpha,\omega]$ contains $1/2$, with $\alpha,1-\omega\le\delta$. Work with each partition in its own orientation. On $x<\alpha$, $\ell\ge1-2\delta$, and either integrand is at most $1-\ell\le2\delta$. For $x\ge\alpha$ we are inside the largest cell, only $x\le1-\omega\le\delta$ contributes, and $\ell\le\delta$. Here
\[
 -\ell\log\ell\le\frac{\ell^d}{e(1-d)},\qquad \ell(1-\ell)\le\ell.
\]
The first inequality maximizes $t^{1-d}\log(1/t)$ on $[0,1]$. Adding both branches and using $q\ge\delta$ yields bounds $8\delta+4\delta^d/[e(1-d)]$ and $12\delta$, respectively. Replacing $8\delta$ by $12\delta^d$ in the first bound covers large $\delta$ as well. Apply \eqref{eq:sep}.
\end{proof}

\subsection{Sharp Orders and Shannon Entropy}
\begin{proof}[Proof of Theorem~\ref{thm:sides}]
The short-side moment follows from Lemma~\ref{lem:transfer}. Use Proposition~\ref{prop:grid} at $s=\theta$ for small $\eps>0$ and $d=d_0$, disintegrating over $\X$. This proves both upper bounds since $\pmin\le\pmin^{d_0}$. The chain rule gives the third bound. In particular $\mathsf P_Z$ approaches $\U$ in total variation.

To see sharpness, at $\beta=0$ the two adjacent masses in the pinned chart are strictly positive and the total is finite almost surely. Choose $0<u_0<1/2$ so $\pmin(0)>u_0$ has positive $\PP$-probability. The masses converge under the common coupling of Section~\ref{sec:mixed}. Fatou's lemma and the pole estimate give
\[
 \liminf_{\eps\downarrow0}\frac{\Pe(\pmin>u_0)}{\eps}
 \ge (2\cc)^{-1}\EE[L_0^r\one_{\{\pmin(0)>u_0\}}]>0.
\]
The left side is finite by the short-side moment. On this event $Z\in[u_0,1-u_0]$ necessarily. Testing the joint event that $\pmin>u_0$ and $Z$ lies outside this interval gives a total variation lower bound $2u_0\Pe(\pmin>u_0)$. A probability supported on a set $G$ has relative entropy at least $-\log\mathsf P_Z(G)$ against $\mathsf P_Z$, by data processing for the indicator. Thus
\[
 \MI(Y;Z)\ge\Pe(\pmin>u_0)\big[-\log\mathsf P_Z([u_0,1-u_0])\big].
\]
The bracket tends to $-\log(1-2u_0)>0$. The remaining lower bound follows by the chain rule.

Reflection $z\mapsto-\bar z$ preserves the pinned field law and the total-length bias. It exchanges the two adjacent shares, leaving $K,D,\pmin,\pmax,B$ unchanged. Hence $J$ is a fair choice independent of these five observables for every $\eps$ considered. This does not assert independence of $J$ from the oriented surface $\X$. Apply the total variation estimate in \eqref{eq:tv} to $(\eps K,\eps D,\pmin,J)$, all functions of $Y$, and use Theorem~\ref{thm:main} and $B=1-\pmin-\pmax$.

For $x=\pmin$ and $z=\pmax$, the entropy identity and concavity of $h_2$ give
\begin{equation}\label{eq:mean}
 0\le S-h_2(z)=(1-z)h_2(x/(1-z))\le h_2(x)
 \le \left(1+\frac1{1-d_0}\right)x^{d_0}.
\end{equation}
Take the continuous value if $z=1$. The last bound follows from $-(1-x)\log(1-x)\le x$ and $\log(x^{d_0-1})\le x^{d_0-1}-1$ for $x>0$. By \eqref{eq:tv}, the mean of $h_2(\pmax)$ differs from $\int_0^1h_2(u)\dd u=1/2$ by $O(\eps)$. Equation~\eqref{eq:mean} and the moment bound finish both entropy assertions.
\end{proof}

\section{The Residual Field and the Finite Correction}\label{sec:residual}
\subsection{A Change of Boundary Measure}
We use the pinned chart \eqref{eq:phi} and the constants of \eqref{eq:params} and \eqref{eq:bias}. Here $x_1=-1/2,x_2=1/2$, $p=r-\eps$, $r=a/\chi$, $\chi=\kappa/4$, $a=1-\chi$, and $2\lambda=-\gamma p$. Set $d_i(z)=|z-x_i|$ and $f=\phi_\beta-(2/\gamma)\log L$. Write $I=1$ if $A>C$ and $I=2$ otherwise. This records the larger adjacent share and is fair by reflection. Indeed, conditional on $\X$, the shares $(A,C)$ have a density relative to the uniform spacing law by Theorem~\ref{thm:kernel}, so a tie has probability zero. The next operation uses the original marks. It suppresses the mass close to $x_i$ by multiplying boundary length by distance from that mark.

\begin{proposition}[Concentration at an Ordinary Corner]\label{prop:conc}
Fix $i\in\{1,2\}$ and put $k=3-i$. For all sufficiently small $\eps>0$ define
\[
 f^\star_i=f+\tfrac2\gamma\log[d_i/m(d_i)],\qquad
 m^\star_i=d_i\,m/m(d_i).
\]
Under $\Pe(\cdot\mid I=i)$, as $\eps\downarrow0$,
\[
 (\eps\log L,f^\star_i,m^\star_i)\ \Longrightarrow\
 (E,\hf_i,\hm_i).
\]
Here the fields are tested on arbitrary finite lists of smooth compactly supported interior functions and boundary probabilities carry the weak topology. In the limit $h$ has law $\PP$, $E\sim\mathrm{Exp}(1)$ is independent of $h$, and
\[
 \hnu_i=d_i^{-1}d_k^{-2\chi}\nu_h,\quad T_i=\hnu_i(\R),\quad\hm_i=\hnu_i/T_i,
\qquad
 \hf_i=h-\tfrac2\gamma\log(d_i T_i)-\gamma\log d_k .
\]
\end{proposition}
The distance moment $m(d_i)$ is positive and finite for small $\eps$ by \eqref{eq:outer}. Under a positive affine re-embedding both distances and their means scale by the same factor. The limiting charges $(2/\gamma,\gamma,2/\gamma)$ at $(x_i,x_k,\infty)$ sum to $2Q$ and yield weights $(\kappa,2,\kappa)$. The limiting perimeter bias has exponent zero. After a cyclic relabelling this is the marked disk in \cite[Remark 2.19]{ASY} at total perimeter one.

\begin{proof}
We first generate a sample with density $V_i^p/\EE V_i^p$. Choose $0<\eps<\min(1/8,\delta_0)$, so $r-\delta_0<p<r$. Put
\[
 x_\eps=-\Lambda(p)=\chi p\eps,\quad
 G_j=G_{it_j},\quad \rho_j=e^{-t_j},\quad
 W_{jp}=\mathcal D_{ij}(p)/d(p).
\]
Use \eqref{eq:tel} with the same nonnegative test in each term, and apply \eqref{eq:tiltidentity} and \eqref{eq:geometric}. For bounded Borel $B$ this gives the exact rule
\begin{equation}\label{eq:gen}
 \frac{\EE[V_i^p B(h)]}{\EE V_i^p}
 =\sum_{j\ge0}(1-e^{-x_\eps})e^{-jx_\eps}
      \EE[W_{jp}B(\mathcal T_{ijp}h)] .
\end{equation}
The weights $W_{jp}$ have mean one. By Lemma~\ref{lem:incr}, their $(1+\eta)$th moments are uniformly bounded as $\eps\downarrow0$ since $d(p)\to d(r)>0$. In particular, writing $\PP_{jp}=W_{jp}\PP$, for every event $A'$ we have
\begin{equation}\label{eq:weightedholder}
 \PP_{jp}(A')\le C\PP(A')^{\eta/(1+\eta)}.
\end{equation}
In the steps leading to the conditional limit take arbitrary deterministic sequences $\eps\downarrow0$, $j\to\infty$. The field before translation has law $\PP_{jp}$ in \eqref{eq:gen}.

\paragraph{Convergence of the Weighted Length.}
Evaluate \eqref{eq:phi} at $\mathcal T_{ijp}h$. Since $2\lambda=-\gamma p$, the terms involving $l$ cancel. The shifted length and moments are
\[
 \nu^{jp}=d_i^{-2\chi}d_k^{-2\chi}(\rho_j\vee d_i)^{-2\chi p}\nu_h,\quad
 \mathcal J_{jp}(s)=\nu^{jp}(d_i^s),\quad L_{jp}=\mathcal J_{jp}(0).
\]
Since $2\chi(1+r)=2$, the densities of $d_i^s\nu^{jp}$ relative to $\nu_h$ converge to those of $d_i^{s-1}\hnu_i$ at every regular point, uniformly in $s\in[s_-,s_+]$. For the entire range use a common bound, up to a constant,
\[
 d_i^{s_- -2}\text{ on } I_i,\qquad
 d_k^{-2\chi}\text{ on } I_k,\qquad
 |x|^{s_+-4\chi-2\chi(r-1/8)}\text{ on } |x|>2
\]
and a constant elsewhere. The first two shell drifts are $s_--a=\chi/2$ and $a$. The exterior drift is $4\chi+2\chi(r-1/8)-s_+-(1+\chi)=\chi/4$. Thus the integral of this bound has a finite small positive moment by the shell estimates in Section~\ref{sec:field}. Dominated convergence gives
\begin{equation}\label{eq:resvar}
 \sup_{s_-\le s\le s_+}
 \big\|d_i^s\nu^{jp}-d_i^{s-1}\hnu_i\big\|_{\rm var}
 \longrightarrow0\quad\PP\text{-almost surely},
\end{equation}
where $\|\cdot\|_{\rm var}$ is the total mass of the variation measure. On a smaller closed interval around one the assertion also holds after multiplying the densities by $(\log d_i)^n$, $n=1,2$, by the strict margins. These errors go to zero in $\PP_{jp}$-probability by \eqref{eq:weightedholder}. In particular $T_i$ is positive, has a small positive moment under $\PP$ and has every negative moment by restricting to a regular arc.

\paragraph{The Effect of the Local Weight.}
We claim that for every fixed bounded Borel functional $B$,
\begin{equation}\label{eq:mixbias}
 \EE[W_{jp}B(h)]\ \longrightarrow\ \EE B(h).
\end{equation}
Let $h_j(z)=h(x_i+\rho_j z)-h_{\rho_j}(x_i)$ on the unit half-disk. By the rescaling in \eqref{eq:rescale}, $W_{jp}=w_p(h_j)$ for the same measurable functional $w_p$ at every scale. The $h_j$ have the same marginal law. Under that law $w_p\to w_r$ in $L^1$, by the integrable supremum in Lemma~\ref{lem:incr} and $d(p)\to d(r)>0$.

For an interior test $\varphi$ of $h$, the potential $K_\varphi(z)=\int_{\HH}\varphi(w)G(w,z)\dd^2 w$ is continuous near $x_i$. The cross covariance with $h_j$ tested on $\psi$ is
\[
 \int \psi(z)\left(K_\varphi(x_i+\rho_j z)
  -\frac1\pi\int_0^\pi K_\varphi(x_i+\rho_j e^{\mathrm i t})\dd t\right)\dd^2z
 \longrightarrow0 .
\]
Joint Gaussianity now gives convergence to independent lists of tests of the two fields. For bounded continuous cylinder functions their product expectations therefore factor in the limit. This extends to $B(h)w_r(h_j)$ as follows. Truncate $w_r$ at a fixed height, approximate both bounded factors in marginal $L^1$ by continuous cylinders with the same uniform bounds, then remove the truncation. The errors are uniform in $j$ because both marginal laws are fixed. Such approximations follow by conditioning on increasing finite lists of a countable generating set of tests and approximating under the resulting finite-dimensional laws. The boundary chaos in $w_r$ is measurable in the completed local field sigma algebra by the exhaustion in Lemma~\ref{lem:incr}. This proves \eqref{eq:mixbias} for fixed functionals, without asserting total variation convergence of the field laws.

By \eqref{eq:mixbias}, any fixed finite list of measurable random elements of Polish spaces constructed from $h$ has its original joint law in the limit under $\PP_{jp}$. Apply this to interior tests of $h$, $\hnu_i$, its mass, and its log-weighted moments on a smaller interval as above. The shifted $m_i^\star$ is $d_i\nu^{jp}/\mathcal J_{jp}(1)$, and the shifted $f_i^\star$ equals
\[
 h-\gamma\log d_i-\gamma\log d_k-\gamma p\log(\rho_j\vee d_i)
       +\tfrac2\gamma\log d_i-\tfrac2\gamma\log\mathcal J_{jp}(1).
\]
Its deterministic part apart from the normalization converges on interior compacts since $\gamma(1+r)=4/\gamma$. Now \eqref{eq:resvar}, positivity of $T_i$ and the continuous mapping theorem give the asserted joint limit of the residual field and probability.

\paragraph{Scale and Observed Label.}
In this paragraph alone let $v$ vary in $(0,\min(1,r))$. On shell $k'$ about $x_i$, \eqref{eq:cap} bounds the additional factor by $e^{2a}e^{2\chi p\min(t_j,t_{k'})}$. By subadditivity and \eqref{eq:shell},
\begin{align*}
 \EE L_{jp}^v&\le C_v\!\left(1+\sum_{k'\ge0}
 e^{2\chi pv\min(t_j,t_{k'})-(av-\chi v^2)t_{k'}}\right)\\
 &\le C'_v(1+j)e^{(av+\chi v^2)t_j}.
\end{align*}
The expectation here is under $\PP$. Outside $I_i$ use the bounded multiplier in \eqref{eq:tilt} and the other two drifts. For $k'\le j$ each term is at most $e^{(av+\chi v^2)t_j}$ since $\chi p\le a$. For $k'>j$ there is additionally a summable factor $e^{-(av-\chi v^2)(k'-j)}$. Given $\delta>0$ choose $\chi v<\delta$. Markov bounds the $\PP$-probability of $\log L_{jp}>(a+\delta)t_j$ by $C_v'(1+j)e^{-v(\delta-\chi v)t_j}$, tending to zero. Apply \eqref{eq:weightedholder}.

On the exterior half of $d_i<\rho_j$ the shifted mass is at least
$c_1 e^{G_j+(2\chi p-a)t_j}U^{\rm out}_{ij}$, where $U^{\rm out}_{ij}$ is the corresponding half of $U_{ij}$. Indeed the tilt there is constant and the factor from $x_k$ is bounded below. Under $\PP$, $G_j/t_j\to0$ in probability by its variance and $\log U^{\rm out}_{ij}/t_j\to0$ in probability by its fixed finite real law. Both conclusions transfer by \eqref{eq:weightedholder}. Since $2\chi p-a\to a>0$, this proves $\log L_{jp}/t_j\to a$ in $\PP_{jp}$-probability and divergence of this exterior mass in probability. The opposite exterior arc has $d_i\ge1$, so its mass is at most $\mathcal J_{jp}(1)$, tight by the joint limit above. Thus the observed $I$ agrees with the generating index with probability tending to one.

\paragraph{Mixing the Scales and Conditioning.}
Take an exponential $E$ of rate one and choose $j_\eps=\lfloor E/x_\eps\rfloor$. The probability of $j_\eps=j$ is exactly the weight in \eqref{eq:gen}. For each fixed realization $E=z>0$,
\[
 0\le z-x_\eps j_\eps<x_\eps,\qquad
 j_\eps\to\infty,\qquad
 \eps t_{j_\eps}\longrightarrow z/a
\]
since $x_\eps/\eps=\chi p\to a$. At this deterministic index, the preceding estimates and Slutsky's theorem give the joint limit $(z,\hf_i,\hm_i)$, with vanishing label error. Integrate bounded continuous tests over $z$ with density $e^{-z}$ by dominated convergence. The residual law is the same for every $z>0$, proving independence.

Finally mix the generating index $i$ fairly. Equation~\eqref{eq:mixture} compares the marginal law of $h$ with $\Pe$ at cost $O(\eps)$ in total variation. For a bounded test times $\one_{\{I=i\}}$, first transfer to this mixture, then replace the observed indicator by the generating indicator at cost bounded by the test norm times the mismatch probability. The resulting limit is one half of the claimed conditional expectation. Divide by $\Pe(I=i)=1/2$, using reflection and absence of ties. This proves the proposition.
\end{proof}

\subsection{The Finite Correction to the Restoration Cost}\label{sec:gap}
In this subsection $F(s)=\log(LZ_s)$ as in Lemma~\ref{lem:transfer}. All limits in distribution involving $i$ use the corresponding branch $I=i$. In particular the preceding proof gives joint convergence of $\mathcal J(s)=\nu(d_i^s)$ and its first two derivatives on a smaller interval about one to $\hnu_i(d_i^{s-1})$ and its derivatives. This follows from the same weighted total variation control, by applying the bounded-functional argument to the limiting random functions in the separable space of twice continuously differentiable functions.

Take $\alpha>0$ small and $s$ in a fixed neighborhood of 1 so that $\alpha<s_-$, $\alpha<1$ and $s,s-\alpha\in(s_-,s_+)$. For the ordered distances $u\le v$ to $x_i$,
\[
 \left||x-y|^s-u^s-v^s\right|\le C u^\alpha v^{s-\alpha}.
\]
If $u\le v/2$ use the mean value theorem on $[v/2,3v/2]$, otherwise use $O(v^s)$. Integrate over both orders, use Jensen under $m$ and divide by $L$ to get
\[
 \begin{aligned}
 |L Z_s-2\mathcal J(s)|&\le L\iint\!\big||x-y|^s-d_i(x)^s-d_i(y)^s\big|\,\dd m(x)\dd m(y)\\
 &\le 2C\big(\mathcal J(s_-)/L\big)^{\alpha/s_-}\mathcal J(s-\alpha)=o_P(1).
 \end{aligned}
\]
The endpoint bounds give uniformity. The positive continuous limiting function of $\mathcal J$ has positive infimum on this compact interval. Hence $\|F-G\|_\infty=o_P(1)$ for $G(s)=\log(2\mathcal J(s))$, and $\|G''\|_\infty=O_P(1)$ on a smaller interval by the preceding convergence. Convexity of $F$ places $F'(\theta)$ between its secants at distance $h_0$ on either side. Thus
\[
 |F'(\theta)-G'(\theta)|\le 2\|F-G\|_\infty/h_0+h_0\|G''\|_\infty/2 .
\]
First fix $h_0$, then decrease it. This proves convergence of the derivative error without differentiating a weak limit.

\begin{proof}[Completion of Theorem~\ref{thm:main}]
In the chart with unit gap put $P_0=\pmin$, $D=-\log P_0$, $\I=\log L-F(\theta)$ and $K=\I+\theta F'(\theta)$. By Theorem~\ref{thm:kernel}, $\I$ is the realized log likelihood at the actual pair against sorted independent length samples, and $K$ is its conditional mean given the erased surface. Set $O_1=(x_2,\infty)$, $O_2=(-\infty,x_1)$,
$R_i^\circ=\hm_i(\one_{O_i}/d_i)$, $H_i=\hm_i(\log d_i)$. On the correct branch $LP_0=\nu(O_i)$. The weighted variation estimate \eqref{eq:resvar} applies to $\one_{O_i}/d_i\le1$, and the secant bound gives $F'(\theta)\Rightarrow H_i$. Consequently, jointly with Proposition~\ref{prop:conc},
\begin{equation}\label{eq:c1}
 (\I-D,K-D)\Rightarrow
 \left(\log(R_i^\circ/2),\,H_i+\log(R_i^\circ/2)\right).
\end{equation}
Here $0<R_i^\circ<1$. Also $\eps D,\eps K$ may replace $\eps\log L$. The bound \eqref{eq:transfer} controls $F'(\theta)$ by fixed secants. Thus both errors are uniformly integrable even after conditioning on the fair label. By reflection and $\Ee(K-\I)=0$, $\EE H_i=0$ and $\Ee(D-K)\to\EE\log(2/R_i^\circ)>\log 2$.

Set $c=2\cc$. We have $B_\beta(p)\to B_0(r)$ as $\eps\downarrow0$. Indeed $L_\beta\to L_0$ almost surely by domination by $L_{\beta_0}$, and the expectation of the difference of powers in \eqref{eq:envelope} converges by domination. The remaining regular part $2B_V(p)$ is continuous. By \eqref{eq:meanpole} we obtain $\Ee\log L-\eps^{-1}\to-B_0(r)/c$.
Since $\Ee K=\Ee\I$ and $\Ee F(\theta)\to\EE\log(2T_i)$ by uniform integrability,
\begin{equation}\label{eq:c2}
 \Ee K=\eps^{-1}+C_\gamma+o(1),\qquad
 C_\gamma=-B_0(r)/c-\EE\log(2T_i).
\end{equation}
The two limits give the remaining assertions.\end{proof}

\subsection{Calibrating a Predictor Without the Surface}

The finite correction has a direct use in the experiment of Section~\ref{sec:prediction}. Figure~\ref{fig:calibration} shows the cost of a relative error in the parameter. Keep the true triangle law at $\eps$, and let the predictor use a parameter $\eta>0$ in the density $\pmin^{\eta-1}/N_\eta$ relative to $\zref$. Write
\[
 \mathcal C_\eps(\eta)=
 \KL(\mathsf P_{\X,T}\Vert\mathsf P_\X\otimes Q_\eta).
\]

\begin{corollary}[Cost of Misspecification]\label{cor:calibration}
For any fixed $t>0$ and either choice of $i$,
\begin{equation}\label{eq:calibration}
 \mathcal C_\eps(t\eps)=\log(1/\eps)+1+\EE\log(2R_i^\circ)
          +\big(t-1-\log t\big)+o(1).
\end{equation}
In particular the limiting excess over $\mathcal C_\eps(\eps)$ is the relative entropy of an exponential of rate one against one of rate $t$. For each sufficiently small $\eps$ the minimum within the family is unique, at $\eta_\eps=\eps+O(\eps^2)$.
\end{corollary}
\begin{proof}
By the density calculation in \eqref{eq:predictor},
\[
 \mathcal C_\eps(\eta)=\Ee(K-D)+\eta\Ee D
       +\log4-\eta\log2-\log\eta-\log(1+\eta).
\]
At $\eta=t\eps$ use $\Ee(K-D)\to\EE\log(R_i^\circ/2)$ and $\eps\Ee D\to1$. For the excess use
\[
 \int_0^\infty e^{-x}\log\frac{e^{-x}}{t e^{-tx}}\dd x
  =\int_0^\infty e^{-x}((t-1)x-\log t)\dd x=t-1-\log t .
\]
The derivative of $\mathcal C_\eps$ in $\eta$ is
$\Ee D-\log2-1/\eta-1/(1+\eta)$. It is strictly increasing from $-\infty$ to a positive limit since $\pmin<1/2$ almost surely. At its unique zero, $1/\eta_\eps=\eps^{-1}+O(1)$ by Theorem~\ref{thm:main}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=2.65cm,y=2.08cm,font=\small]
\draw[slate,->] (0,0)--(4.27,0) node[right] {$t$};
\draw[slate,->] (0,0)--(0,1.92) node[above right] {excess cost in nats};
\foreach \x in {1,2,3,4}{\draw[slate] (\x,.025)--(\x,-.04) node[below] {\x};}
\foreach \z in {0.5,1,1.5}{\draw[slate!22] (0,\z)--(4,\z);\node[left] at (0,\z) {$\z$};}
\draw[tealref,very thick] plot[domain=.075:4,samples=181] (\x,{\x-1-ln(\x)});
\fill[tealref] (1,0) circle(2.1pt);
\foreach \x/\y in {.5/.193147,2/.306853}{
 \draw[densely dashed,umber] (\x,0)--(\x,\y);
 \fill[umber] (\x,\y) circle(1.9pt);}
\node[above right,umber] at (.5,.22) {$0.193$};
\node[above left,umber] at (2,.33) {$0.307$};
\node[tealref] at (2.42,1.28) {$t-1-\log t$};
\end{tikzpicture}
\caption{The limiting penalty within the explicit family of predictors. Halving the parameter costs about $0.193$ nats. Doubling it costs about $0.307$ nats. The reference is the predictor at $t=1$. The best unrestricted predictor uses the actual marginal law of the lengths.}
\label{fig:calibration}
\end{figure}

\section{The Typical Deficit and Its Fluctuations}\label{sec:fluct}
Fix $\gamma$ as in Theorem~\ref{thm:fluct}. We find pairs that force a deficit at the same radius that controls the binary test. Both estimates retain the \emph{same} semicircle average up to errors smaller than its standard deviation. We use the sampling identity \eqref{eq:gen} directly, so the proof needs no rate in Proposition~\ref{prop:conc}.

\subsection{A Lower Bound from Two Distant Points}
Use the notation of Section~\ref{sec:metric}. For a point $o$ of the metric space put $u(x)=d(o,x)$ and $U=m(u)$. We have $Z\le2U$ and $D_x\ge u(x)-U$. Denote the deficit by $\delta=\log2-\MI$.

\begin{lemma}[Distant Points]\label{lem:far}
Let $m$ be a Borel probability on a separable metric space, with $0<Z<\infty$. For any $o$ let $F=\{x:u(x)\ge5U\}$. Then
\begin{equation}\label{eq:far}
 \delta\ \ge\ (\log2-1/2)\,P(F\times F).
\end{equation}
For any Borel set $B$ the probability $e_0$ that the two membership indicators agree satisfies
\begin{equation}\label{eq:radupper}
 e_0\le\frac{2}{Z}\left(\int_B u\,\dd m+U m(B^c)\right).
\end{equation}
\end{lemma}
\begin{proof}
On $F$, $D_x\ge4U\ge2Z$. Thus $0<f\le Z/D_x+Z/D_y\le1$ almost surely under $P$ on $F\times F$. By $\log f\le f-1$,
\[
 f/2-1-\log(f/2)\ge\log2-f/2\ge\log2-1/2 .
\]
Integrate on $F^2$ in the first nonnegative term of Theorem~\ref{thm:metric}. In particular, for Borel $A_1,A_2\subset F$ with $d(x,y)\ge d_0>0$ on $A_1\times A_2$,
\[
 \delta\ge(\log2-1/2)\,d_0\,m(A_1)m(A_2)/Z .
\]
For the upper estimate integrate $d(x,y)\le u(x)+u(y)$ over the two agreement rectangles. Since $m(B)\le1$ and $\int_{B^c}u\,\dd m\le U$, \eqref{eq:radupper} follows from
\[
 Ze_0\le 2m(B)\int_B u\,\dd m+2m(B^c)\int_{B^c}u\,\dd m .\qedhere
\]
\end{proof}

We also need a bound valid when the radial profile is atypical. Take $d(x,y)=|x-y|^s$ with $s_*\le s\le1$ as in Section~\ref{sec:bitrate}. Write $\nu=Lm$. Use the two regular arcs $J_1,J_2$ of Section~\ref{sec:mixed} and a third arc $J_3=[-1/8,1/8]$. Set $H_0=\min_{1\le k\le3}\nu(J_k)$ and suppose $H_0>0$. Then
\begin{equation}\label{eq:globalfloor}
 \delta\ge c\,(H_0/L)^3(1+LZ/H_0)^{-2}.
\end{equation}
Indeed $D_x\le 2+LZ/H_0$ for $x$ in the three arcs by averaging $D_x\le d(x,z)+D_z$ over $z\in J_3$ with its conditional probability. In the second term of the metric deficit identity integrate over $x\in J_3,y\in J_1,w\in J_2$, where $w$ is the third point in $D_x+D_y-d(x,y)$. The distance $d(x,y)$ is bounded below, and $d(x,w)+d(w,y)-d(x,y)\ge d(x,w)$ is also bounded below. Each integration supplies a factor at least $H_0/L$. This gives \eqref{eq:globalfloor}, including $s=1$ where a different ordering of the three arcs could give zero slack.

\subsection{Where the Two Bounds Meet}
Fix the generating corner $i$ in \eqref{eq:gen}. We use the field \emph{before} translation under $\PP$ or $\PP_{jp}$, and compute all lengths from $\nu^{jp}$ of Section~\ref{sec:residual}. In this section $T$ denotes depth and $Z$ the pair normalizer. Put
\[
 T=t_j,\quad G_n=G_{it_n},\quad L=L_{jp},\quad \ell=\log L,\quad
 s=\theta,\quad Z=Z_s,\quad \mathcal J=\mathcal J_{jp}(s).
\]
At fixed $i,j$ the law before translation is $\PP_{jp}=W_{jp}\PP$ from \eqref{eq:gen}, whereas $\nu^{jp}$ already contains the deterministic shift. Set $o=x_i$, so $u=d_i^s$ and $U=\mathcal J/L$. In particular $\delta_\eps$ and $\mathcal A_\eps$ here are evaluated on $m=\nu^{jp}/L$. Fix $0<\eps\le\eps_0$ with $\eps_0<\min(1/8,\delta_0)$ sufficiently small that $s\in[s_*,1]$, where $s_*=(1+s_-)/2>a=1-\chi$. Let
\[
 n_*=\lfloor aj\rfloor,\qquad t_*=t_{n_*}=aT+O(1),\qquad G_*=G_{n_*}.
\]
Unlike the level $\ell$ chosen by the length, $t_*$ is deterministic at fixed $j$.

\begin{lemma}[The Intermediate Scale]\label{lem:profile}
At fixed $0<\gamma<2$, for every $1\le q<\infty$ there exists $C_q=C_q(\gamma)$ such that for either corner, every integer $j\ge0$ and $0<\eps\le\eps_0$,
\begin{align}
 \|\ell-aT\|_{L^q(\PP_{jp})}&\le C_q(\sqrt T+\eps T),\label{eq:deptherror}\\
 \|\mathcal A_\eps-\chi\ell+G_*\|_{L^q(\PP_{jp})}
    &\le C_q(T^{1/4}+\eps T).\label{eq:profileerror}
\end{align}
Under $\PP_{jp}$ the variable $G_*$ has law $\mathcal N(0,2\chi t_*)$.
\end{lemma}

\begin{proof}
We first show that $\ell$ lies within order $\sqrt T+\eps T$ of $t_*$. A Gaussian increment over a distance $\sqrt T$ has typical size $T^{1/4}$. To use this fact at a cut chosen from the field, we prove a bound simultaneously over all the shells.

\paragraph{Shell Masses.}
For $0\le n<j$ let $S_n=\{e^{-t_n-1}<d_i\le e^{-t_n}\}$, and let $S_j=\{d_i\le e^{-T}\}$ be the entire inner interval. Set $M_n=\nu^{jp}(S_n)$. By \eqref{eq:shell}, \eqref{eq:rescale} and the explicit multiplier of Section~\ref{sec:residual},
\begin{equation}\label{eq:radialmass}
 \log M_n=(a-2\chi\eps)t_n+G_n+\log Y_n+O(1),
       \qquad 0\le n\le j .
\end{equation}
For $n<j$ use the original shell variable $Y_n=Y_{it_n}$ with the other vertex factor included. The multiplier $d_i^{-2\chi p}$ lies between $e^{2\chi p t_n}$ and $e^{2\chi p(t_n+1)}$. For $n=j$ it is constant and $Y_j=U_{ij}$ in \eqref{eq:rescale}, with the other vertex factor bounded above and below. The exponent is $2\chi p-a=a-2\chi\eps$. Thus for some $\lambda_0>0$,
$\sup_{j\ge0,\,0\le n\le j}\EE e^{\lambda_0|\log Y_n|}<\infty$. Indeed take $\lambda_0<\min(1,r)$. The outer shells have the moment bounds of \eqref{eq:shell}. For $U_{ij}$ use the moment below $r$ and restrict to a regular subinterval of the rescaled shell for the negative moment. No independence across shells is needed.

There is a single random $\mathcal R\ge1$ with $\EE e^{c\mathcal R}<\infty$ for some $c>0$, such that
\begin{equation}\label{eq:radreg}
 |\log\mathcal J|+|\log(LZ)|+|\log H_0|
  +\log(1+\nu^{jp}(I_i^c))\le \mathcal R .
\end{equation}
Indeed, the common density bounds used for \eqref{eq:resvar} dominate $\mathcal J$ by a variable with a finite positive moment. These are deterministic majorants for the densities for \emph{all} $j$ and small $\eps$, including $j=0$. The three arcs are away from the marked points, with uniformly comparable positive multipliers, giving all negative moments for $H_0$. We have $cH_0\le LZ\le2\mathcal J$ by the two separated arcs and the triangle inequality. Also $\nu^{jp}(I_i^c)\le C\mathcal J$ and $H_0\le C\mathcal J$. For a common choice of $\mathcal R$, take a sufficiently large constant times one plus the positive log of that dominating integral and the sum of the negative log parts of the three unshifted regular masses. This gives \eqref{eq:radreg} and the exponential moment by H\"older.

\paragraph{The Radial Gaussian Term.}
Under $\PP$, \eqref{eq:cov} gives $\cov(G_n,G_m)=2\chi\min(t_n,t_m)$. Let $h_j$ be the recentered field of Section~\ref{sec:residual}. For $n\le j$ and every smooth test $\varphi$ supported in the open unit half-disk,
\[
 \cov(G_n,(h_j,\varphi))
 =\frac{\gamma}{2}\int (2t_n-2t_n)\varphi(z)\,\dd^2z=0.
\]
In fact the original covariance with the unscaled semicircle average is $2t_n$ throughout the smaller disk and also after averaging over its bounding semicircle. This includes $n=j$ by integrability of the logarithm on a circle. Joint Gaussianity and a countable generating set of tests give independence of the \emph{whole list} from $h_j$. Since $W_{jp}$ is measurable in this recentered field by \eqref{eq:rescale} and has mean one, the radial list has exactly its original law under $\PP_{jp}$. No such assertion is needed for $Y_n$ or the location $\ell$ of the cut.

Define
\[
 B_T=\mathcal R+\log(2+T)+\eps T+\max_{n\le j}|\log Y_n|
                       +\max_{n\le j}|G_n| .
\]
Under $\PP$ the two maxima have $L^q$ norms at most $C_q\log(2+T)$ and $C_q\sqrt T$, respectively, by a union bound on exponential tails and the Gaussian martingale maximal inequality. For the second bound, stop $\exp(\lambda G_n-\chi\lambda^2 t_n)$ at the first crossing of $x>0$ by $G_n$, or at $j$ if earlier crossing fails. Taking $\lambda=x/(2\chi T)$ bounds the crossing probability by $\exp(-x^2/(4\chi T))$. The same holds for $-G_n$. The uniform $L^{1+\eta}$ density bound used in \eqref{eq:weightedholder} transfers the moment bounds to $\PP_{jp}$ by H\"older at the larger order $q(1+\eta)/\eta$. Thus
\begin{equation}\label{eq:brough}
 \|B_T\|_{L^q(\PP_{jp})}\le C_q(\sqrt T+\eps T),
 \qquad |\ell-aT|\le C B_T .
\end{equation}
The last bound uses $M_j\le L$ and the sum of the $j+1$ masses in \eqref{eq:radialmass} plus the exterior. This proves \eqref{eq:deptherror}.

For finer control choose $0<\rho_0<\min(a,s_*-a)/2$ and let $\rho=\rho_0 T^{-1/4}$. Put
\[
 V_T=\max_{0\le n\le j}\big(|G_n-G_*|-\rho|t_n-t_*|\big)_+ .
\]
For $\sigma,\tau\in\{-1,1\}$ put $S_k'=\sigma(G_{n_*+\tau k}-G_*)$, $0\le k\le m$, where $m=j-n_*$ for $\tau=1$ and $m=n_*$ for $\tau=-1$. In each of the four lists the increments are independent centered Gaussians of variance $2\chi$ under $\PP_{jp}$. For $\tau=-1$ use the filtration of the reversed increments, without conditioning on $G_*$. Put $\lambda'=\rho/\chi$. Since $\chi(\lambda')^2=\rho\lambda'$, the Gaussian moment formula gives the mean-one martingale
\[
 M_k'=\exp\{\lambda'(S_k'-\rho k)\},\qquad 0\le k\le m .
\]
Indeed the ratio of consecutive terms is independent of the past and has mean one. Stop at the first crossing of $x>0$ by $S_k'-\rho k$, or at $m$ if there is none. On a crossing the stopped value is at least $e^{\lambda'x}$. This is the finite form of Ville's inequality \cite[Lemma 1]{HRMS}. A union bound gives
\[
 \PP_{jp}(V_T>x)\le4e^{-\rho x/\chi},\qquad
 \EE_{jp} V_T^q\le 4\Gamma(q+1)(\chi/\rho)^q,
\]
where $\EE_{jp}$ denotes expectation under $\PP_{jp}$. We used the tail integral in the second bound. In particular $\|V_T\|_{L^q(\PP_{jp})}\le C_q T^{1/4}$.
Set
\[
 B_T'=\mathcal R+\log(2+T)+\eps T+\max_{n\le j}|\log Y_n|+V_T+\rho B_T .
\]
We have $\|B_T'\|_{L^q(\PP_{jp})}\le C_q(T^{1/4}+\eps T)$. Since $|t_*-\ell|\le C B_T$, equation~\eqref{eq:radialmass} gives the simultaneous bounds
\begin{equation}\label{eq:radband}
 \big|\log M_n-a t_n-G_*\big|\le C B_T'+\rho|t_n-\ell|,
       \qquad 0\le n\le j.
\end{equation}

\paragraph{The Upper Bound.}
First suppose $B_T\le c_0T$, where $c_0>0$ is a sufficiently small fixed constant. In particular $\ell$ is separated from $t_0$ and $T$ by a positive fraction of $T$, and $a\ell+G_*\ge0$. These assertions follow from \eqref{eq:brough}, $|G_*|\le B_T$, and $1\le B_T$. Use the binary test with $B=\{d_i\le e^{-\ell}\}$. From \eqref{eq:radband},
\begin{align}
 m(B^c)&\le \exp\{-\chi\ell+G_*+C B_T'\},\label{eq:farupper}\\
 \int_B d_i^s\,\dd\nu^{jp}&\le
       \exp\{-(s-a)\ell+G_*+C B_T'\}.\label{eq:nearupper}
\end{align}
Indeed, for \eqref{eq:farupper} sum over $t_n<\ell$. After factoring out $\exp(a\ell+G_*+CB_T')$, the remaining series is bounded by the geometric sum with decay $a-\rho>0$. Include the exterior by \eqref{eq:radreg} and then divide by $L$. For \eqref{eq:nearupper} use $t_n\ge\ell-1$ and multiply each mass by $e^{-s t_n}$, including the innermost mass. The decay is $s-a-\rho>0$, uniformly bounded away from zero. This also covers a shell straddling $\ell$.

To see the normalization explicitly, multiply numerator and denominator in \eqref{eq:radupper} by $L$ to obtain
\[
 e_0\le\frac{2}{LZ}\left(\int_B d_i^s\,\dd\nu^{jp}+\mathcal J\,m(B^c)\right).
\]
Since $-(s-a)\ell=-\chi\ell+(1-s)\ell$ and $(1-s)\ell\le C\eps T$, \eqref{eq:radreg} gives $e_0\le e^b$ for $b=-\chi\ell+G_*+C B_T'$. The entropy cost in Lemma~\ref{lem:binary} is at most $e_0\log(2e/e_0)$, an increasing function of $e_0\in[0,1]$ with value zero at zero. For $b<0$ its bound is $e^b(\log(2e)-b)$ and $-b\le CT$ here. For $b\ge0$ use $\delta_\eps\le\log2$. Absorbing $\log(2+T)$ gives
\begin{equation}\label{eq:du}
 \log\delta_\eps\le-\chi\ell+G_*+C B_T'.
\end{equation}

\Needspace{10\baselineskip}
\paragraph{The Matching Lower Bound.}
On the same event choose an index $n<j$ with
\[
 \ell-4\mathcal R-2\le t_n\le\ell-4\mathcal R-1 .
\]
Indeed, if $|\ell-aT|\le C B_T$, it suffices to choose $(C+4+t_0+2)c_0<\min(a,1-a)$, since $1\le\mathcal R\le B_T$. Thus $t_0+4\mathcal R+2\le\ell<T$. Take $n=\lfloor\ell-4\mathcal R-1-t_0\rfloor$. This selection is measurable, and \eqref{eq:radband} holds simultaneously at every candidate index. On this entire shell $S_n$,
\[
 u(x)\ge e^{-(t_n+1)}\ge e^{4\mathcal R-\ell}\ge 5\mathcal J/L=5U .
\]
Here $s\le1$ and $\mathcal R\ge1$. The arc $J_3$ is also in $F$ since $d_i\ge3/8$ there and $5U\le5e^{\mathcal R-\ell}$. The two sets are separated by at least $1/4$. Applying \eqref{eq:far} to the ordered rectangle $S_n\times J_3$ gives
\begin{equation}\label{eq:dl}
 \delta_\eps\ge c\,\frac{M_n H_0}{L(LZ)}
 \ge \exp\{-\chi\ell+G_*-C B_T'\}.
\end{equation}
In fact $\log M_n\ge a\ell+G_*-C B_T'-(a+\rho)(4\mathcal R+2)$ by \eqref{eq:radband}. The factors $H_0$ and $LZ$ cost at most $2\mathcal R$ in the logarithm by \eqref{eq:radreg}. The remaining $L^{-1}$ changes $a\ell$ to $-\chi\ell$. The same radial fluctuation therefore enters both bounds, as illustrated in Figure~\ref{fig:intermediate}.

On the complementary event $B_T>c_0T$, \eqref{eq:globalfloor} and \eqref{eq:radreg} give
$0\le\mathcal A_\eps\le C(1+|\ell|+\mathcal R)$. Thus the error in \eqref{eq:profileerror} is at most $C(T+B_T)\le C' B_T^2/T$ there. By \eqref{eq:brough} at order $2q$ this last bound has $L^q$ norm at most $C_q(1+\eps^2 T)$. Together with \eqref{eq:du}--\eqref{eq:dl} this proves \eqref{eq:profileerror}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[mint] (0,0) rectangle (5.4,3.32);
\fill[sand] (5.4,0) rectangle (9,3.32);
\draw[->,slate] (0,0)--(9.47,0) node[right] {$t$};
\draw[->,slate] (0,0)--(0,3.6);
\node[anchor=west,fill=white,inner sep=1.5pt] at (.13,3.03){log contribution};
\draw[tealref,very thick] (0,.48)--(5.4,2.64);
\draw[umber,very thick,dashed] (5.4,2.64)--(9,1.68);
\draw[ink,dotted,thick] (5.4,0)--(5.4,2.64);
\draw[slate,dotted] (0,2.64)--(5.4,2.64);
\fill[ink] (5.4,2.64) circle(2.2pt);
\node[left] at (0,2.64) {$-\chi\ell$};
\node[below] at (0,0){$0$};
\node[below] at (5.4,0){$\ell\approx aT$};
\node[below] at (9,0){$T$};
\node[tealref,fill=mint] at (2.3,2.08) {$at-\ell$};
\node[umber,fill=sand] at (7.43,2.75) {$-\chi t$};
\node[tealref] at (2.9,.55) {outer mass};
\node[umber] at (7.28,.55) {inner moment};
\fill[tealref!25] (4.8,0) rectangle (5.11,2.46);
\draw[tealref,line width=1.3pt] (4.8,2.40)--(5.11,2.524);
\draw[->,ink] (4.27,3.61) node[left]{shell $S_n$ in \eqref{eq:dl}} --(4.95,2.51);
\end{tikzpicture}
\caption{The intermediate shell in Lemma~\ref{lem:profile}. At depth $t$ the radius is $e^{-t}$. Suppressing the Gaussian term and smaller errors, the outer contribution increases up to $t=\ell$ and the inner contribution decreases afterwards. The narrow strip just to the left represents $S_n$ in \eqref{eq:dl}. Its width is exaggerated. This schematic uses $a=3/5$ and $\chi=2/5$.}
\label{fig:intermediate}
\end{figure}

\subsection{Mixing the Depths}
\begin{proof}[Proof of Theorem~\ref{thm:fluct}]
We start with the pinned log length $\ell=\log L_\beta$ under the true law or the equal mixture in \eqref{eq:mixture}. Write $\widetilde{\PP}_\eps$ for that mixture. Conditional on the generating corner its construction is \eqref{eq:gen}. With an independent rate-one exponential draw $E$ for the index, set
\[
 j=\left\lfloor\frac E{\chi p\eps}\right\rfloor,\qquad
 T=t_0+j,\qquad t_*=t_0+\lfloor aj\rfloor .
\]
Here the independent draw is made after the generating corner has been chosen. Given $E$ and that corner, use the corresponding $\PP_{jp}$ followed by translation. Since $\chi p=a-\chi\eps$,
\begin{equation}\label{eq:floorclock}
 |\eps aT-E|+|\eps t_*-E|\le C\eps(1+E).
\end{equation}
The variable $N=-G_*/\sqrt{2\chi t_*}$ has the standard Gaussian law for every conditional choice, hence is independent of $E$. This independence does not require the remaining shell masses to be independent of $N$.

By Lemma~\ref{lem:profile}, for every $q\ge1$ on this coupling,
\begin{align}
 \|\eps\ell-E\|_q&=O_q(\sqrt\eps),\notag\\
 \left\|\sqrt\eps\,(\mathcal A_\eps-\chi\ell)
                 -\sqrt{2\chi E}\,N\right\|_q&=O_q(\eps^{1/4}).
 \label{eq:couplefluct}
\end{align}
Indeed $\|\eps T\|_q$ is bounded for all $q$. Integrating the two conditional estimates gives the stated errors, and replacing $\sqrt{\eps t_*}$ by $\sqrt E$ costs $O_q(\sqrt\eps)$ by \eqref{eq:floorclock} and $|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$. This proves the joint weak limit with $\ell$ under $\widetilde{\PP}_\eps$. Transfer it to $\Pe$ by \eqref{eq:mixture}, which has error $O(\eps)$ for bounded tests.

\paragraph{Unbounded Tests.}
For clarity, set $Y_\eps=\sqrt\eps(\mathcal A_\eps-\chi\ell)$ on the pinned space, using $\ell=\log L_\beta$ and evaluating $\mathcal A_\eps$ on the normalized boundary length of the same field. The total variation comparison alone would not give moment convergence. For small $\eps>0$, $p>0$ and
\[
 L_\beta^p\le C\big(V_1^p+V_2^p+\mathcal O_*^p\big).
\]
The first two terms in the numerator of $\Ee |Y_\eps|^q$ are controlled after normalization by \eqref{eq:couplefluct}, since $\EE V_i^p/\EE L_\beta^p$ stays bounded. For the last term, \eqref{eq:globalfloor} gives on the original pinned space
\[
 0\le\mathcal A_\eps\le C\big(1+|\ell|+|\log H_0|+\log^+R_{1,*}\big)
\]
by \eqref{eq:sand}. The right side has every finite moment uniformly under $\PP$. Indeed $H_0\le L_\beta\le L_{\beta_0}$, the regular arcs have all negative moments, $L_{\beta_0}$ has a small positive moment, and Lemma~\ref{lem:mixed} controls $R_{1,*}$. Apply H\"older with $\xi=1/2$ and exponents $(r+\xi)/r$ and $(r+\xi)/\xi$, using \eqref{eq:T} and $\mathcal O_*^p\le 1+\mathcal O_*^r$. In detail, writing $b'=(r+\xi)/\xi$ and $R'=1+|\ell|+|\log H_0|+\log^+R_{1,*}$, we obtain
\[
 \frac{\EE[\mathcal O_*^p |Y_\eps|^q]}{\EE L_\beta^p}
 \le C_q\eps^{1+q/2}\,
  \|1+\mathcal O_*^r\|_{(r+\xi)/r}
  \|R'\|_{q b'}^q=O_q(\eps^{1+q/2})
\]
by \eqref{eq:pole}. Both norms on the right are under $\PP$.

It follows that $Y_\eps$ is bounded in every finite $L^q(\Pe)$. The same holds for $\eps\ell$ by Corollary~\ref{cor:logL}. The proof of Theorem~\ref{thm:main} in Section~\ref{sec:intrinsic} gives $\|K-\ell\|_{L^q(\Pe)}=O_q(1)$. Replace $\ell$ by $K$ in both coordinates and use
$\eps\mathcal A_\eps=\chi\eps K+\sqrt\eps\,[\sqrt\eps(\mathcal A_\eps-\chi K)]$.
Slutsky's theorem and uniform integrability now give \eqref{eq:fluct}, including the mixed moments. For the latter one applies H\"older at strictly larger orders.

\paragraph{The Limit Law and Quantiles.}
For real $u$ the characteristic function of the last limit variable is
\[
 \EE\exp\{\mathrm i u\sqrt{2\chi E}\,N\}
   =\int_0^\infty e^{-(1+\chi u^2)z}\dd z
   =\frac1{1+\chi u^2}.
\]
This is the characteristic function of the density $e^{-|x|/\sqrt\chi}/(2\sqrt\chi)$, giving \eqref{eq:window}. Here and in \eqref{eq:window} the probabilities average over surfaces. Since the law is continuous at zero, the threshold $-\sqrt\eps\log c$ gives the stated probability $1/2$ for any fixed multiplier $c>0$. The first-order law gives, for $t>0$,
\begin{equation}\label{eq:bitcdf}
 \Pe\{\delta_\eps\le e^{-t/\eps}\}
    =\Pe\{\eps\mathcal A_\eps\ge t\}\longrightarrow e^{-t/\chi}.
\end{equation}
Take $t$ just above and just below $\chi\log(1/q)$ and use the definition of the lower quantile. This proves \eqref{eq:quantile} even if the prelimit law has atoms.
\end{proof}

\paragraph{Prediction from Either the Field or the Lengths.}
In this paragraph let $H$ denote either predictor $K$ or $D$. Define $R_H=(\mathcal A_\eps-\chi H)/\sqrt{2\chi H}$ on $H>0$, with value zero otherwise. Then
\begin{equation}\label{eq:student}
  (\eps H,R_H)\ \Longrightarrow\ (E,N).
\end{equation}
For $H=K$ divide the last coordinate of \eqref{eq:fluct} by the square root of $2\chi$ times the first. The limiting first coordinate is positive almost surely. For $H=D$, \eqref{eq:exp} gives $\sqrt\eps(D-K)\to0$ in probability, so the same argument applies. In particular for every fixed $0\le u<v<\infty$ and $z>0$,
\[
 \Pe\!\left(\left.|\mathcal A_\eps-\chi H|\le z\sqrt{2\chi H}\ \right|\ u<\eps H\le v\right)
 \longrightarrow 2\Phi(z)-1 ,
\]
where $\Phi$ is the standard normal distribution function. Indeed the numerator before conditioning and the denominator converge by continuity of their limiting sets, and the latter tends to $e^{-u}-e^{-v}>0$. The independence in \eqref{eq:student} gives the ratio. This applies to fixed intervals, without asserting a conditional limit at individual values of $H$.

Figure~\ref{fig:width} compares the interval based on this last formula with the fixed-width interval of \eqref{eq:window}. For $H=D$, the center on the deficit scale is $\pmin^\chi$, so the calculation needs no field data.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=3.36cm,y=.93cm,font=\small]
\foreach \v in {1,2,3,4}{
 \draw[slate!20] (0,\v)--(3,\v);
 \node[left,slate] at (0,\v) {$\v$};}
\draw[slate,->] (0,0)--(0,4.43) node[above right,ink]{scaled half-width};
\draw[slate,->] (0,0)--(3.16,0) node[right,ink]{$x=\eps H$};
\foreach \xx in {0,1,2,3}{
 \draw[slate] (\xx,0)--(\xx,-.07) node[below] {$\xx$};}
\draw[umber,very thick,dashed] (0,2.302585)--(3,2.302585);
\draw[tealref,very thick] plot[domain=0:1.73205,samples=90,variable=\t] ({\t*\t},{2.3261743*\t});
\node[tealref,fill=white,inner sep=2pt] at (1.14,3.64) {$\Phi^{-1}(0.95)\sqrt{2x}$};
\draw[tealref,thin] (1.44,3.49)--(1.67,3.01);
\node[umber,fill=white,inner sep=2pt] at (2.51,1.91) {$\log 10$};
\end{tikzpicture}
\caption{Two intervals for $\mathcal A_\eps$ centered at $\chi H$, for either $H=K$ or $H=D$. Half-widths are multiplied by $\sqrt{\eps/\chi}$. The dashed choice gives $90\%$ limiting coverage overall. The solid choice uses the observed value of $H$ and has the same limiting coverage in each fixed positive-probability range of $\eps H$. These curves show limiting prescriptions, with no finite-sample guarantee.}
\label{fig:width}
\end{figure}

\paragraph{Further Consequences.}
Two other forms of the result are useful. The variable $\delta_\eps^{\eps/\chi}$ tends in law to a uniform variable on $(0,1)$. Further, the root mean square error of the logarithmic prediction is given by
\begin{equation}\label{eq:rmse}
 \eps\,\Ee(\mathcal A_\eps-\chi K)^2\longrightarrow 2\chi .
\end{equation}
The estimate for the mean can be sharpened to $\Ee\mathcal A_\eps=\chi/\eps+O(\eps^{-1/4})$. Indeed \eqref{eq:couplefluct} gives $\widetilde{\EE}_\eps Y_\eps=O(\eps^{1/4})$ by centering. Cauchy--Schwarz against the variation measure in \eqref{eq:mixture}, using both second moment bounds, changes this expectation by at most $O(\sqrt\eps)$. Now use \eqref{eq:mgf}. In contrast the asymptotic of $\Ee\delta_\eps$ in Theorem~\ref{thm:oneintro} requires separate control of exceptional surfaces. The weak limit \eqref{eq:bitcdf} at fixed $t$ does not give that mean.

\section{Comparison with the Boundary Three-Point Function}\label{sec:comparison}

We use the positive GMC moments of \cite{RZ}, omitting the Gamma factors in the unnormalized correlations. They locate the known pole and give a check on the uniform split.

For positive $t_1,t_2,t_3$ write $\mathfrak H_\beta(t_1,t_2,t_3)$ for the expectation in \cite[(1.18)--(1.19)]{RZ} with charges $\gamma,\gamma,\beta$ at $0,1,\infty$. Write $\mathfrak R(x,y)$ for the tail coefficient in \cite[(1.37)--(1.38)]{RZ} at charge $\gamma$ and side weights $x,y$. In particular $\mathfrak R(x,x)=x^r\mathfrak R(1,1)$. At the level of the anchored field, for $0<\eps$ small,
\begin{equation}\label{eq:weighted}
 \mathfrak H_\beta(t_1,t_2,t_3)
    =\EE\big[L_\beta^p(t_1 A+t_2 B+t_3 C)^p\big].
\end{equation}
To verify this, translate $(x_1,x_2)$ to $(0,1)$. The scale in \eqref{eq:affine} is one. Apply \eqref{eq:dis} with the positive weighted sum of the three lengths in place of the total. In the translated chart, relative to Wick-normalized boundary chaos, the multiplier is
\[
 |x|^{-2\chi}|x-1|^{-2\chi}
 \exp\{(\kappa+\gamma\beta/2-2)l(x)\}.
\]
This agrees with \cite[(1.9), (1.12), (1.18)]{RZ}. The power in \eqref{eq:weighted} must vary with the charge.

By \cite[Lemma 1.9, (1.36)]{RZ}, since $\gamma/2<\gamma<Q$,
\begin{equation}\label{eq:known}
 \lim_{\beta\downarrow0}\beta\,\mathfrak H_\beta(t_1,t_2,t_3)
 = 2(Q-\gamma)\big(\mathfrak R(t_1,t_2)+\mathfrak R(t_2,t_3)\big).
\end{equation}
For all weights equal to one, \eqref{eq:pole} and $\beta=\gamma\eps$ therefore give $\cc=r\mathfrak R(1,1)$. Equivalently, $V_i$ has exactly the law in \cite[(1.37)]{RZ} with equal cutoffs $R$ and weights one, by translation of the log covariance inside $(-1,1)$. Integrating the tail expansion in their Proposition~1.10 gives the same coefficient. The two-variable estimate \eqref{eq:pole} also controls changes of moment order at fixed field parameter.

\begin{corollary}\label{cor:reflection}
For $x,y>0$, the normalized reflection coefficient at the ordinary boundary charge satisfies
\[
 \frac{\mathfrak R(x,y)}{\mathfrak R(1,1)}
 =\int_0^1 (tx+(1-t)y)^r\dd t
 =\begin{cases}
 \displaystyle\frac{x^{r+1}-y^{r+1}}{(r+1)(x-y)},&x\ne y,\\[4pt]
 x^r,&x=y.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Divide \eqref{eq:weighted} for $(x,y,y)$ by the same identity for $(1,1,1)$. The quotient is $\Ee(xA+y(1-A))^p$. Under Theorem~\ref{thm:sides}, $A$ tends to a half mixture of zero and a uniform variable. Since the argument stays in a compact subset of $(0,\infty)$ and $p\to r$, the limit is half the sum of $y^r$ and the displayed integral. Compare with \eqref{eq:known} and use homogeneity on the diagonal.
\end{proof}

\paragraph{An Independent Check.}
To recover the corollary directly from \cite[(1.14), (1.29), (5.121) and (5.122)]{RZ}, write $b'=\gamma/2$, $D_0=\log(x/y)$ and $w=D_0/(i\pi\gamma)$. The double sine identities give
\[
 S_{b'}(b'+w)S_{b'}(b'-w)
 =\frac{S_{b'}(b'+w)}{S_{b'}(1/b'+w)}
 =\frac{\sin(\pi b'w)}{\sin(\pi w/b')}.
\]
The reciprocal product divided by its value at zero, multiplied by the exponential factor in the reflection formula, gives
\[
 (xy)^{r/2}\chi\,\frac{\sinh(D_0/(2\chi))}{\sinh(D_0/2)} .
\]
Using $1/\chi=r+1$ gives the same divided difference, with the continuous value on the diagonal. In particular, this check does not use the conditional pair argument.

At $\kappa=2$ one can also check the absolute scale of the pole without special functions. Here $r=1$ and $a=1/2$. On $(-1,1)$ the unweighted expected length is Lebesgue measure. Hence $d(1)=\int_{e^{-1}<|y|<1}|y|^{-1}\dd y=2$, so the coefficient $2\cc$ for the two vertices in \eqref{eq:pole} is $8$.

If $r$ is a positive integer, the limiting transforms in \eqref{eq:weighted} only test a polynomial of degree $r$ in the side shares. The conditional estimate \eqref{eq:tv} works at these parameters too. It retains the underlying rooted surface, which is absent from the three side lengths.

For nonintegral $r$ one can recover the weak limit of the shares from the transform. Indeed any subsequential limit on the closed simplex has the same expectations of $(1+t_1A+t_2B+t_3C)^r$ for $|t_j|<1/2$, by \eqref{eq:weighted} and \eqref{eq:known} after normalization. Expand around the origin. The series converges uniformly on smaller polydisks, and every binomial coefficient is nonzero. All mixed moments are thus determined, and polynomials are dense in the continuous functions on the simplex. The uniform split with a fair side label gives these transforms by the displayed reflection formula. This argument only identifies a marginal law.

\subsection{Scope and Further Questions}
The arguments above concern the ordinary insertions at two corners, no bulk area tilt, and $W\ge2$. There are two different obstructions to extending the result. For $\kappa/2<W<2$ the power $\theta$ is negative. Finiteness of the gap integral is then a question about pairs close to the diagonal. If the erased charges themselves change, even the reference law of two independent length samples requires a new justification.

For the observable in Theorem~\ref{thm:fluct}, a natural next question is the size of the signed correction to $\Ee\mathcal A_\eps-\chi/\eps$. Our bound uses the absolute oscillation of the radial field over a random interval. Improving it calls for control of the dependence between the location of the cut and the increment there.

The coefficient $c_\gamma^{\rm bit}$ in \eqref{eq:bitconstant} is expressed as a finite integral. It would be useful to evaluate it explicitly or determine its behavior as $\gamma$ approaches $2$. A second question is whether the bounded remainder in the surface information of Theorem~\ref{thm:prediction} has a limit. A weak limit of the side shares by itself gives no control of that remainder.

\paragraph{Formal Verification.}
The Lean 4 library checks selected steps. In particular, \texttt{DistancePair} and \texttt{FarPair} prove bounds on expected log likelihoods in Sections~2 and~12. Section~2 identifies the information quantity. For Lemma~12.2, \texttt{Radial} proves the Gaussian crossing estimate uniformly over cuts. For Theorem~1.6, \texttt{Fluctuation} proves joint weak convergence given the coupling and transfer estimates. The field construction, tilted mass estimates and moment convergence remain analytic arguments. The tagged sources are available at
\begin{center}\small
\url{https://github.com/DWuuuuuu/lqg-entropy-lean/tree/stage-10}.
\end{center}
\paragraph{Use of Generative AI.}
OpenAI Codex assisted with developing and checking the mathematical arguments, including the one-bit rate and the fluctuation law, searching the literature, preparing the figures, writing the manuscript and formalizing selected steps in Lean.

\Needspace{23\baselineskip}
\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{HRMS}
\small\raggedright\setlength{\itemsep}{5pt}\setlength{\parskip}{0pt}
\bibitem[AM]{AM} D.~F.~Andrews and C.~L.~Mallows.
\emph{Scale Mixtures of Normal Distributions}.
J.\ R.\ Stat.\ Soc.\ Ser.\ B \textbf{36} (1974), 99--102.
\href{https://doi.org/10.1111/j.2517-6161.1974.tb00989.x}{doi:10.1111/j.2517-6161.1974.tb00989.x}.

\bibitem[AHS]{AHS} M.~Ang, N.~Holden and X.~Sun.
\emph{Conformal welding of quantum disks}.
Electron.\ J.\ Probab.\ \textbf{28} (2023), paper 52, 1--50. \arx{2009.08389}.

\bibitem[ARSZ]{ARSZ} M.~Ang, G.~R\'emy, X.~Sun and T.~Zhu.
\emph{Derivation of all structure constants for boundary Liouville CFT}.
Preprint (2023), revised 2024. \arx{2305.18266}.

\bibitem[ASY]{ASY} M.~Ang, X.~Sun and P.~Yu.
\emph{Quantum triangles and imaginary geometry flow lines}.
Ann.\ Inst.\ Henri Poincar\'e Probab.\ Stat.\ \textbf{62} (2026), 751--801. \arx{2211.04580v4}.

\bibitem[Ber]{Ber} N.~Berestycki.
\emph{An elementary approach to Gaussian multiplicative chaos}.
Electronic Communications in Probability \textbf{22} (2017), paper 27.
\arx{1506.09113}.

\bibitem[DMS]{DMS} B.~Duplantier, J.~Miller and S.~Sheffield.
\emph{Liouville quantum gravity as a mating of trees}. Ast\'erisque \textbf{427} (2021), viii+257 pp. \arx{1409.7055}.

\bibitem[DS]{DS} B.~Duplantier and S.~Sheffield.
\emph{Liouville Quantum Gravity and KPZ}. Invent.\ Math.\ \textbf{185} (2011), 333--393. \arx{0808.1560}.

\bibitem[Gray]{Gray} R.~M.~Gray.
\emph{Entropy and Information Theory}. Second edition, Springer, 2011.
\href{https://ee.stanford.edu/~gray/it.pdf}{Author's online edition}.

\bibitem[HS]{HS} N.~Holden and X.~Sun.
\emph{Liouville quantum gravity: from random planar maps to conformal field theory}.
ICM survey (2025). \arx{2510.16431}.

\bibitem[HRMS]{HRMS} S.~R.~Howard, A.~Ramdas, J.~McAuliffe and J.~Sekhon.
\emph{Time-uniform Chernoff bounds via nonnegative supermartingales}.
Probab.\ Surv.\ \textbf{17} (2020), 257--317. \arx{1808.03204}.

\bibitem[Hu]{Huang} Y.~Huang.
\emph{Tail Profile of Bulk Gaussian Multiplicative Chaos Measures I: Bulk/Boundary Quotients}. Preprint (2025). \arx{2502.09121}.

\bibitem[HL]{HL} Y.~Huang and Y.~Liu.
\emph{Bulk/boundary quotients of Gaussian multiplicative chaos measures II: Tail profile of bulk Gaussian multiplicative chaos measures in the exact scale-invariant case}.
Preprint (2025). \arx{2509.17363}.

\bibitem[RV]{RV} R.~Rhodes and V.~Vargas.
\emph{Gaussian multiplicative chaos and applications: a review}.
Probability Surveys \textbf{11} (2014), 315--392.
\arx{1305.6221}.

\bibitem[RV2]{RV2} R.~Rhodes and V.~Vargas.
\emph{The Tail Expansion of Gaussian Multiplicative Chaos and the Liouville Reflection Coefficient}. Ann.\ Probab.\ \textbf{47} (2019), 3082--3107. \arx{1710.02096}.

\bibitem[RZ]{RZ} G.~R\'emy and T.~Zhu.
\emph{Integrability of boundary Liouville conformal field theory}.
Comm.\ Math.\ Phys.\ \textbf{395} (2022), 179--268. \arx{2002.05625v4}.

\bibitem[SW]{SS} S.~Sheffield and M.~Wang.
\emph{Field-measure correspondence in Liouville quantum gravity almost surely commutes with all conformal maps simultaneously}.
Preprint (2016), revised 2017. \arx{1605.06171}.

\bibitem[SY]{SY} X.~Sun and P.~Yu.
\emph{SLE partition functions via conformal welding of random surfaces}.
Int.\ Math.\ Res.\ Not.\ \textbf{2024} (2024), no.~24, 14763--14801. \arx{2309.05177v3}.

\bibitem[Wo]{Wong} M.~D.~Wong.
\emph{Universal Tail Profile of Gaussian Multiplicative Chaos}. Probab.\ Theory Related Fields \textbf{177} (2020), 711--746. \arx{1902.04054}.

\bibitem[Wu1]{Wu} D.~Wu.
\emph{The SLE Bubble Measure via Conformal Welding of Quantum Surfaces}.
Preprint (2023), revised 2026. \arx{2302.13992v5}.

\bibitem[Wu2]{Thesis} D.~Wu.
\emph{Topics in Random Conformal Geometry: SLE Bubble Measures, Conformal Weldings of Liouville Quantum Gravity Surfaces, and Applications}.
Ph.D. thesis, University of Pennsylvania, 2023. Research revision (2026), \arx{2612.21438}.
\end{thebibliography}
\end{document}